\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\usepackage{tikz}

\newcommand{\C}{\mathbb{C}}

\begin{document}

\title[Keller maps of geometric degree six, seven and eight]{Plane Keller maps of geometric degree\\ six, seven and eight}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{December 13, 2026}
\subjclass[2020]{Primary 14R15; Secondary 14E20, 14H20}
\keywords{Jacobian conjecture, Keller map, geometric degree, Puiseux expansion}
\hypersetup{pdftitle={Plane Keller maps of geometric degree six, seven and eight},pdfauthor={Manvir Jaswal},pdfkeywords={Jacobian conjecture, Keller map, geometric degree, Puiseux expansion}}

\begin{abstract}
A plane Keller map is a polynomial map of $\C^2$ whose Jacobian determinant is a nonzero constant, and its geometric degree is the number of preimages of a general point. We prove that no plane Keller map has geometric degree six, seven or eight. The argument also excludes degrees two to five, which were known, so a counterexample to the plane Jacobian conjecture has geometric degree at least nine. The proof studies the poles of one coordinate function on a general fiber of the other through the Puiseux expansions of that fiber at infinity, and the same argument serves all three degrees.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

A \emph{plane Keller map} is a polynomial map $(f,g)\colon\C^2\to\C^2$ whose Jacobian determinant $f_xg_y-f_yg_x$ is a nonzero constant. The plane Jacobian conjecture \cite{BCW} asserts that every plane Keller map is an automorphism. A general point of $\C^2$ has $[\C(x,y):\C(f,g)]$ preimages under a Keller map. When this number is one the map is birational, and Keller \cite{Keller} showed that it is then an automorphism (see \cite[p.~4]{Sigray}). This paper excludes three more values of this number.

\begin{theorem}\label{thm:main}
Let $f,g\in\C[x,y]$ be polynomials whose Jacobian determinant $f_xg_y-f_yg_x$ is a nonzero constant. Then the geometric degree of $(f,g)$, the number of preimages of a general point of $\C^2$, which equals $[\C(x,y):\C(f,g)]$, is not $6$, $7$ or $8$.
\end{theorem}

The value two was known, as Orevkov records \cite[p.~587]{Orevkov3}, and he excluded three \cite[Thm.~1.1]{Orevkov3}. Domrina and Orevkov excluded four for maps with one dicritical component \cite[Thm.~1]{DomrinaOrevkov}, and Domrina in general \cite{Domrina}. Żołądek excluded five \cite[Thm.~6.12]{Zoladek}, and Sigray excluded two to five by one method \cite[Thm.~9.1]{Sigray}. So a counterexample to the conjecture had geometric degree at least six, as recorded in \cite[p.~462]{MakarLimanov} and \cite[p.~18]{BGV}. With \cref{thm:main} this becomes the following, which by \cref{prop:small} does not depend on those earlier results.

\begin{corollary}\label{cor:nine}
A plane Keller map that is not an automorphism has geometric degree at least $9$.
\end{corollary}

\subsection{Pole shapes}\label{sec:intro-shapes}

Let $(f,g)$ be a plane Keller map of geometric degree $d$ that is not an automorphism, and let $c=f_xg_y-f_yg_x$. After automorphisms of the source and the target we may assume (\cref{sec:normal,sec:tree}) that $\deg f/\deg g=\alpha/\beta$ in lowest terms with $2\le\alpha<\beta$, and that $f$ has degree $k$ in $x$ and $l$ in $y$, with $k>l>0$ and with $x^ky^l$ among its monomials. A general fiber $f=A$ is a smooth irreducible affine curve. Let $\Gamma$ be its smooth projective model and $p$ its genus. On $\Gamma$ the function $g$ has degree $d$, and since $df\wedge dg=c\,dx\wedge dy$ has no zero, $g$ has no critical point on the affine curve. So the poles of $g$, and all its ramification, lie at the points of $\Gamma$ over infinity.

We reach these points through the Puiseux expansions of $y$ along $f=A$ in fractional powers of $w^{-1}$, where $w=x+y$. There are $k+l$ of them. Expansions that agree up to a given exponent form a group, and the groups form a finite tree whose root is the group of all $k+l$. On $l$ of them $y$ stays bounded, and at the corresponding points of $\Gamma$, the \emph{$x$-side}, $g$ is finite. Its poles arise at vertices of the tree on the other side, the \emph{$y$-side}, where $x$ stays bounded. Once conjugate groups are identified, the parts of the tree on the two sides are truncations of the two components of the Eggers--Wall tree of the expansions \cite[\S3, Def.~3.3]{Sigray}. At a vertex, write the expansions of its group as $y=\phi(w)+\eta\,w^{-u}$, where $\phi$ is their common part, $w^{-u}$ is the next power and $\eta$ is a new variable; $(w,\eta)$ is a Newton--Puiseux chart in the sense of Żołądek \cite[Def.~2.5]{Zoladek}. Then $f=w^{m}P(\eta)+\cdots$ and $g=w^{n}R(\eta)+\cdots$ with polynomials $P$ and $R$. Since $dw\wedge d\eta=w^{u}\,dx\wedge dy$, the Jacobian condition gives $m+n\ge1-u$; while $m>0$ and $m+n>1-u$ it makes $R$ a constant times $P^{n/m}$, and where $m+n=1-u$ it becomes
\begin{equation}\label{eq:identity}
mPR'-nP'R=c.
\end{equation}
A vertex with $m+n=1-u$ and $m>0$ is a \emph{pole vertex}. There $P$ and $R$ have simple roots and no common root, by \eqref{eq:identity}, each root of $P$ continues to a single point of $\Gamma$, and $g$ has a pole at each of these points; every pole of $g$ arises in this way. Let $\kappa$ be the least common denominator of the exponents up to and including $u$, and $\nu$ the factor by which $u$ increases the denominator. Then $(\kappa m,\kappa n)=t(\alpha,\beta)$ and $(\deg P,\deg R)=s(\alpha,\beta)$ for positive integers $t$ and $s$, and counting the poles of $g$ with their orders gives
\begin{equation}\label{eq:count}
d=\sum\frac{ts\alpha\beta}{\nu},
\end{equation}
the sum running over the pole vertices, with conjugate groups counted once. We call the multiset of the tuples $(\alpha,\beta,t,s,\nu)$, one for each pole vertex, the \emph{pole shape} of $(f,g)$. The tuple of a pole vertex is part of Sigray's multiplicity data \cite[Notation~5.3]{Sigray}, and he lists the data whose term in \eqref{eq:count} is at most six \cite[Prop.~9.1]{Sigray}.

Only finitely many pole shapes are possible for each $d$. For $\nu>1$ each of $P$ and $R$ is a power of $\eta$ times a polynomial in $\eta^\nu$, and \eqref{eq:identity} at $\eta=0$ shows that one of them does not vanish there and the other vanishes simply. So $\nu$ divides one of $s\alpha$ and $s\beta$, the other is $1$ modulo $\nu$, and $\nu$ is prime to $s$ and divides $\alpha$ or $\beta$. It follows that every term of \eqref{eq:count} is an integer at least $\beta\ge3$. A pole shape with a single vertex also has $s\ge2$: there $s$ is the value of an integer $M$ attached to every split with $u<1$ (\cref{sec:tree}), and $M=1$ would propagate back along the tree to the first split on the $y$-side, where it is impossible. With these rules the pole shapes of degree at most eight can be listed by hand (\cref{sec:edges}); they are in \cref{tab:shapes}. At each degree from six to eight the hard case has two pole vertices: two copies of $(2,3,1,1,2)$ at six, the only shape $(2,3,1,1,2)+(2,3,1,2,3)$ at seven, and two copies of $(2,3,1,2,3)$ at eight.

\begin{table}[ht]
\caption{The pole shapes of degree at most eight}\label{tab:shapes}
\begin{tabular}{@{}rl@{}}
\toprule
$d$ & pole shapes\\
\midrule
$2,3,5$ & none\\
$4$ & $(2,3,1,2,3)$\\
$6$ & $(2,5,1,3,5)$,\quad $(3,5,1,2,5)$,\quad $(2,3,1,1,2)+(2,3,1,1,2)$\\
$7$ & $(2,3,1,1,2)+(2,3,1,2,3)$\\
$8$ & $(2,3,2,2,3)$,\quad $(2,7,1,4,7)$,\quad $(4,7,1,2,7)$,\\
 & $(2,3,1,2,3)+(2,3,1,2,3)$,\quad $(3,4,1,1,3)+(3,4,1,1,3)$\\
\bottomrule
\end{tabular}
\end{table}

The count \eqref{eq:count} with its congruences, the divisibility of root multiplicities along an edge of the tree and the propagation of $M=1$ back to the $y$-side are in Sigray's thesis \cite[Statement~5.2, Props.~5.3--5.8, Statement~8.4, Cor.~8.1, Props.~8.3--8.4]{Sigray}, and he uses them to exclude degrees two to five \cite[Thm.~9.1]{Sigray}. The estimates on $\Gamma$ described next and the last step at each degree are new.

\subsection{Degrees six, seven and eight}\label{sec:intro-degrees}

Two estimates on $\Gamma$, one in each direction, do most of the work. From below, the ramification of $g$ on the $x$-side is at least $(k-l)/2$ (\cref{sec:edges}), so the Riemann--Hurwitz formula for $g$ gives
\begin{equation}\label{eq:RH}
2p-2\ge-2d+r_\infty+\tfrac12(k-l),
\end{equation}
where $r_\infty$, the ramification of $g$ over $\infty$, is read off from the pole shape. At each vertex where the expansions separate, the Jacobian condition gives an identity of the same kind as \eqref{eq:identity}, and following these identities from the pole vertices back to the $y$-side, as Sigray does \cite[\S9]{Sigray}, bounds $k-l$ from below. From above, scale $f$ to be monic in $y$ over $\C[x+y]$, and let $H\in\C[x,y]$ be the polynomial part of $f^{1/\alpha}$ expanded in descending powers of $y$. This is the approximate $\alpha$-th root of $f$ in the sense of Abhyankar and Moh \cite[\S6, (6.1)--(6.2), pp.~42--45]{AbhyankarMoh} (see also \cite[p.~148]{Moh83}), and since $\alpha\ge2$ it does not change when $f$ is replaced by $f-A$. A contour integral around the groups of the tree shows that, in the shapes of \cref{tab:shapes}, $H$ is finite on $\Gamma$ away from the poles of $g$ and has pole order at most $o/\beta$ where $g$ has pole order $o$ (\cref{sec:H}). So $H$ has degree at most $d/\beta$ on $\Gamma$. Estimates of this kind for the orders of approximate roots go back to Abhyankar and Moh \cite[(7.1), pp.~50--51]{AbhyankarMoh}, and Moh extended them to groups of Puiseux expansions \cite[Thm.~1.1, p.~149]{Moh83}; here they serve to make $H$ a map of low degree from $\Gamma$ to the line. If $H$ has degree one on $\Gamma$, then $\Gamma$ is rational. If it has degree two, let $\sigma$ be the involution of $\Gamma$ over $H$. Either $g\circ\sigma=g$, or the $2p+2$ fixed points of $\sigma$ are, apart from poles of $g$, zeros of $g-g\circ\sigma$, whose poles the pole shape controls; this bounds $p$ by $2$, $3$ or $4$, according to the shape.

At degree six the two shapes with one vertex have $\beta=5$, so $H$ has degree one and $\Gamma$ is rational, while the tree gives $p\ge1$. In the hard shape the tree gives $k-l\ge36$, hence $p\ge6$ by \eqref{eq:RH}, while $H$ has degree two and the fixed-point count gives $p\le2$ unless $g\circ\sigma=g$. So $g$ is a cubic polynomial in $H$ on each general fiber.

At degree seven, following the two paths of the tree, which end at $(2,3,1,1,2)$ and at $(2,3,1,2,3)$, back to the vertex where they meet gives $k-l\ge36$, hence $p\ge5$ by \eqref{eq:RH}. Since seven is odd, $g\circ\sigma\ne g$, and the fixed-point count gives $p\le3$.

At degree eight the shapes $(2,7,1,4,7)$ and $(4,7,1,2,7)$ have $\beta=7$, so $\Gamma$ is rational, while the tree gives $p\ge1$, with nothing to spare in \eqref{eq:RH} when $(k,l)=(30,12)$. For $(2,3,2,2,3)$ the tree gives $p\ge5$, and for two copies of $(3,4,1,1,3)$ it gives $p\ge10$. In the hard shape $p\ge5$ needs ramification $19$ on the $x$-side. The tree gives $k-l\ge37$, hence $19$, except in one case, in which the two paths meet where the expansions of the $y$-side first separate and $(k,l)=(40,10)$; there the $x$-side has ramification at least $k-2l=20$. In all three remaining shapes $H$ has degree two and the fixed-point count gives $p\le4$ unless $g\circ\sigma=g$, so $g\circ\sigma=g$. Then $g$ is a rational function of degree four in $H$ on each general fiber, with no finite pole or a single simple one.

So at degrees six and eight the tree leaves $g$ a function of $H$ on each general fiber, and these functions come from a single rational function of two variables, so that $g\in\C(f,H)$ (\cref{sec:function}). The last step, also in \cref{sec:function} and the same at both degrees, excludes $g\in\C(f,H)$. Write $g=A(f,H)/B(f,H)$ with coprime $A,B\in\C[X,Y]$. Applying the derivation $\{f,\cdot\}=f_x\partial_y-f_y\partial_x$ to $g\,B(f,H)=A(f,H)$ gives
\begin{equation}\label{eq:JD}
\{f,H\}\,D=c\,B(f,H),\qquad D=A_Y(f,H)-g\,B_Y(f,H).
\end{equation}
From \eqref{eq:JD} we show that if $B$ has degree at most one in $Y$, then $A/B\in\C^\times Y+\C[X]$, unless $H$ is constant on each component of some fiber of $f$. In the shapes at degrees six and eight, $H$ is unbounded on every fiber of $f$, special fibers included, because its leading term at a pole vertex does not depend on the fiber. So $g$ would be of degree one in $H$, not three or four.

\begin{proposition}\label{prop:small}
A plane Keller map that is not an automorphism does not have geometric degree $2$, $3$, $4$ or $5$.
\end{proposition}

\Cref{tab:shapes} has no shape at degrees two, three and five. At degree four the tree gives $k-l\ge18$ and $p\ge3$, while $H$ has degree at most $4/3$, hence one, on $\Gamma$, so that $\Gamma$ is rational. The proof is given after \cref{cor:Hdeg}.

\subsection{Other work}\label{sec:intro-other}

\Cref{cor:nine} is a statement about the plane. The Jacobian conjecture is false in dimension three, by a map of Alpöge that is written out in \cite[Thm.~3.3]{Gao}, and there are Keller maps of $\C^3$ with six, seven and eight preimages over a general point \cite[Thms.~3.11 and~4.2]{KistnerShaska}.

Bounds of another kind concern total degrees. Moh showed, leaving some cases to the reader, that a counterexample has $\max\{\deg f,\deg g\}>100$ \cite[p.~211]{Moh83}, and Guccione, Guccione, Horruitiner and Valqui prove that $\max\{\deg f,\deg g\}\ge125$ unless \mbox{$\{\deg f,\deg g\}=\{72,108\}$} \cite[Thm.~2.1]{GGHV}. The geometric degree is at most $\deg f\cdot\deg g$ by Bézout's theorem, but composing with a triangular automorphism of the target can raise the total degrees without changing the geometric degree, so neither kind of bound follows from the other by comparing degrees.

Orevkov considered maps with one dicritical component and a branch curve with one place at infinity and two characteristic pairs there, under his condition $(*)$, and wrote a computer program that finds all positive integral solutions of his relations for a given number $N$ of sheets; it found none with $N<9$ and one with $N=9$, for which $f$ and $g$ would have degrees $48$ and $64$ \cite[\S2.4]{Orevkov2001}. Adachi proves the shape of the boundary from which Orevkov derives these relations, and deduces that such a map has at least ten sheets \cite[Cor.~1.3]{Adachi}. Domrina and Orevkov expected their methods to show that a counterexample has at least nine sheets \cite[Introduction]{DomrinaOrevkov}, and Sigray found a tree with nine sheets that passes all the restrictions of his thesis, with degrees $48$ and $64$, one of the four exceptional cases of Moh \cite[p.~7]{Sigray}.

Public repositories on GitHub also work on the problem. The Jacobian Two repository shows that the monodromy group of a Keller map of geometric degree six is $A_6$ or $S_6$ \cite{Alok}, and van Rijn shows that it is primitive at degrees five and six \cite{vanRijn}; our argument makes no use of monodromy. The jc2 repository works with Sigray's tree: it shows that at a prime degree no pole shape has a single vertex \cite{jc2Sheet}, counts seven shapes at degree eight and removes the two with a single vertex and $s=1$ \cite{jc2Sheet,jc2Book}, and excludes degree seven within its own list of cases, whose completeness it leaves open \cite{jc2Tower,jc2Audit}.

\begin{remark}\label{rem:moskowicz}
Moskowicz \cite{Moskowicz} states that no plane Keller map has prime geometric degree, which would include degree seven. The proof of \cite[Thm.~3.2]{Moskowicz} deduces degree two from the property that every nonconstant monomial in $x$ and $y$ generates the extension, and the property does not force degree two: for every $n\ge2$ the extension $\C(x,y)$ of $\C((2x-y)^n,y-x)$ is cyclic of degree $n$, its automorphisms multiply $2x-y$ by $n$-th roots of unity and fix $y-x$, and none but the identity fixes a nonconstant monomial, so every such monomial generates the extension \cite[\S2]{jc2Moskowicz}. We do not use \cite{Moskowicz}.
\end{remark}

Our argument leaves degree nine open. There the pole count allows one, two or three pole vertices, three only as three copies of $(2,3,1,1,2)$, and when $\beta=3$ even the bound $\deg_\Gamma H\le d/\beta$ would allow $H$ to have degree three on $\Gamma$, in which case $\Gamma$ has no involution over $H$ for the fixed-point count.

\section{The normal form and the general fiber}\label{sec:normal}

Let $(f_0,g_0)$ be a plane Keller map of geometric degree $d$ that is not an automorphism. Among the maps obtained from $(f_0,g_0)$ by composing with polynomial automorphisms of $\C^2$ on both sides, choose one, $(f,g)$, for which the pair $(\deg f,\deg g)$ is least in the lexicographic order. Then, after a linear change of the source coordinates, $f$ has degree $k$ in $x$ and $l$ in $y$, with $k\ge l>0$ and with $x^ky^l$ among its monomials, and $g$ has degree $\beta k/\alpha$ in $x$ and $\beta l/\alpha$ in $y$, with $x^{\beta k/\alpha}y^{\beta l/\alpha}$ among its monomials, where $\deg f/\deg g=\alpha/\beta$ in lowest terms and $2\le\alpha<\beta$. This normal form goes back to Abhyankar \cite[Prop.~17.4, Thms.~18.13 and~19.2]{Abhyankar}; in this form it is \cite[Lemma~2.1, Statement~2.1]{Sigray}. So $\alpha$ divides $k$ and $l$, and the leading forms of $f$ and $g$ are constant multiples of $x^ky^l$ and $x^{\beta k/\alpha}y^{\beta l/\alpha}$. We write $\{h,h'\}=h_xh'_y-h_yh'_x$, so that $\{f,g\}=c$.

Since $df\wedge dg=c\,dx\wedge dy$, the differential $df$ vanishes nowhere, and every fiber of $f$ is smooth. A general fiber is also irreducible. The algebraic closure of $\C(f)$ in $\C(x,y)$ is the function field of a curve onto which the plane, and hence a general line, maps dominantly, so by Lüroth's theorem it is $\C(U/V)$ with coprime $U,V\in\C[x,y]$. Write $f=N(U,V)/D(U,V)$ with coprime binary forms $N$ and $D$ of the same degree. Each linear factor of $D(U,V)$ is prime to $N(U,V)$, because $U$ and $V$ are coprime, so it is a nonzero constant, $f$ being a polynomial. Two such factors that are not proportional cannot both be constant, so after a Möbius change of $U/V$ we may take $V=1$, and then $f=h(U)$ with $h\in\C[t]$. As $df=h'(U)\,dU$ vanishes nowhere and the polynomial $U$ takes every value, $h$ has degree one. Hence it is $\C(f)$, the generic fiber of $f$ is geometrically irreducible, and so is a general fiber.

Let $f=A$ be a general fiber, $\Gamma$ its smooth projective model and $p$ its genus. For a general $A'$ the $d$ preimages of $(A,A')$ are the points of the fiber where $g=A'$, and none of the finitely many points of $\Gamma$ over infinity has $g=A'$. So $g$ has degree $d$ on $\Gamma$.

\section{The tree at infinity}\label{sec:tree}

Put $w=x+y$. By \cref{sec:normal} the polynomial $f(w-y,y)$ has degree $k+l$ in $y$ with a constant leading coefficient, and we scale $f$, and with it $c$, so that $f$ is monic in $y$ over $\C[w]$. The $k+l$ roots of $f-A$ in $y$ are convergent Puiseux series in $w^{-1}$. If $x$ and $y$ both tended to infinity along a root, the monomial $x^ky^l$ would dominate all others in $f$, which lie in the rectangle $[0,k]\times[0,l]$. So, by the leading form of $f$, $y$ is bounded on $l$ of the roots, the \emph{$x$-side}, and $x$ is bounded on the other $k$, the \emph{$y$-side}.

For a rational number $u$, the truncation of a root at \emph{height} $u$ is the sum of its terms of exponent greater than $-u$, and the roots with a given truncation $\phi$ form a \emph{group} at height $u$. As in the introduction we write them as $y=\phi(w)+\eta\,w^{-u}$, let $\kappa$ be the least common denominator of the exponents of $\phi$ and of $u$, and let $\nu$ be the quotient of $\kappa$ by the denominator of $\phi$. Substituting $y=\phi(w)+\eta w^{-u}$ and $x=w-y$ in $f-A=\prod_s(y-y_s)$, a factor with $y_s$ in the group is $(\eta-a_s)w^{-u}$ plus lower terms, $a_s$ being the coefficient of $w^{-u}$ in $y_s$, and every other factor has a leading term that does not depend on $\eta$. So
\[
f-A=w^{m}P(\eta)+\cdots,
\]
where the dots stand for lower powers of $w$, and $P$ is a constant times $\prod(\eta-a_s)$ over the group. Thus $\deg P$ is the size of the group, and along a fixed root the degree $m$ is a continuous, piecewise linear function of $u$, with slope minus the size of the group. While $m>0$, $P$ is the coefficient of $w^m$ in $f$, so the groups and their polynomials do not depend on $A$, and neither do the heights where $m$ reaches $0$ and the truncations there, as $m$ has slope minus the size of the group. Along every root $m$ reaches $0$, and there the leading coefficient is $P(\eta)-A$, where $P$, the coefficient of $w^0$ in $f$, does not depend on $A$ and has the size of the group as its degree. We take $A$ so general that all these equations have simple nonzero roots. A \emph{split} is a height at which a group with $m>0$ divides, that is, $P$ has at least two distinct roots. The groups at splits, ordered by inclusion, form a finite tree. Its root is the group of all $k+l$ roots at height $-1$, where $y=\eta w$ and $P$ is a constant times $\eta^l(\eta-1)^k$; the root $0$ of $P$ leads to the $x$-side and the root $1$ to the $y$-side. The continuation of $w$ around infinity permutes the roots and the groups, and we identify conjugate groups. In the same way $g=w^{n}R(\eta)+\cdots$, with $n$ continuous and piecewise linear in $u$ along a root.

In the coordinates $(w,\eta)$ the Jacobian determinant of two functions is $w^{-u}$ times their bracket, because $dw\wedge d\eta=w^{u}\,dx\wedge dy$. If $\Phi=w^{e}\Phi_0(\eta)+\cdots$ is a series with $\{f,\Phi\}=c$, the candidate leading term of the Jacobian determinant of $f$ and $\Phi$ in $(w,\eta)$ is ${w^{m+e-1}(mP\Phi_0'-eP'\Phi_0)}$, while the determinant itself is $c\,w^{-u}$. Hence
\begin{equation}\label{eq:bracket}
m+e\ge1-u,\qquad mP\Phi_0'-eP'\Phi_0=\begin{cases}0&\text{if }m+e>1-u,\\ c&\text{if }m+e=1-u.\end{cases}
\end{equation}
At a height $u<1$ where $m>0$ and $P$ is not constant put $\lambda=(1-u)/m$. Powers $f^r$ with rational $r$ are taken as series in the chart, expanded by the binomial series about $w^{mr}P^r$ for a fixed determination of $P^r$; the constants $c_r$ below depend on these determinations, and the products $c_rf^r$ do not.

\begin{lemma}\label{lem:subtract}
Let $u<1$, $m>0$ and $P$ nonconstant. There are a finite set $S$ of rational numbers greater than $\lambda-1$ and nonzero constants $c_r$ such that $g-\sum_{r\in S}c_rf^r$ has degree $1-u-m$ with leading coefficient $Q/P$, where $Q$ is a polynomial and
\begin{equation}\label{eq:Q}
PQ'-\lambda P'Q=CP,\qquad C=c/m.
\end{equation}
The set $S$ and the constants are unique. The polynomial $Q$ vanishes simply at each root of $P$, and its other zeros are simple. For every root of $P$ of multiplicity $j$, and for $j=\deg P$, $\lambda j\ne1$, and $\deg Q$ is $1$ or $\lambda\deg P$. If $i$ is the least common multiple of the denominators of the elements of $S$, with $i=1$ for $S=\emptyset$, then $P$ is a constant times $\chi^i$ for a polynomial $\chi$, and $i$ divides $\kappa m$. The roots of $P$ are permuted with their multiplicities by multiplication by $\nu$-th roots of unity, and if $\nu>1$, then $Q\in\eta\,\C[\eta^\nu]$ and $\deg Q\equiv1\pmod\nu$.
\end{lemma}

\begin{proof}
Put $\Phi=g$. While $\Phi$ has degree $e>1-u-m$, \eqref{eq:bracket} makes its leading coefficient a constant multiple of $P^{e/m}$, and we subtract the corresponding multiple of $f^{e/m}$. By induction the coefficients of $\Phi$ lie in $\C[\eta,1/P]$: the leading coefficient $c_rP^r$ does, so $P^r$ is rational and so are the coefficients of $f^r$. The exponents of $f$ and $g$ in the chart lie in $\kappa^{-1}\mathbb{Z}$, and $mr=e$, so all exponents of $\Phi$ do, and the degree drops by at least $1/\kappa$ at each step. It never drops below $1-u-m$ by \eqref{eq:bracket}, and $\Phi\ne0$ since $\{f,\Phi\}=c$. So the process stops at degree $1-u-m$, and with $Q$ equal to $P$ times the leading coefficient, \eqref{eq:bracket} becomes \eqref{eq:Q}. Two such decompositions of $g$ differ by $\sum(c_r-c'_r)f^r$, whose degree, if it is not zero, is greater than $1-u-m$, so the decomposition is unique. Each $P^r$ with $r\in S$ is rational, so $P$ is a constant times an $i$-th power; and $\kappa mr\in\mathbb{Z}$ for $r\in S$, so $i$ divides $\kappa m$.

Let $\zeta$ be a root of $P$ of multiplicity $j$ and $h$ the order of the rational function $Q$ at $\zeta$. If $h\ne\lambda j$, the left side of \eqref{eq:Q} has order $j+h-1$ at $\zeta$, and the right side has order $j$, so $h=1$. If $h=\lambda j$, the left side has order at least $j+h>j$, which is impossible. So $h=1\ne\lambda j$, and since the leading coefficient lies in $\C[\eta,1/P]$, $Q$ is a polynomial. At a zero of $Q$ of order $h$ where $P$ does not vanish, the left side has order $h-1$ and the right side order $0$, so $h=1$. The same comparison at infinity gives $\deg Q=1$ or $\deg Q=\lambda\deg P$, and $\lambda\deg P\ne1$.

Let $\kappa'=\kappa/\nu$ be the denominator of $\phi$. The substitution that multiplies $w^{1/\kappa}$ by $e^{2\pi\sqrt{-1}/\nu}$ and $\eta$ by $e^{2\pi\sqrt{-1}\kappa'u}$ fixes $w$ and $\phi(w)+\eta w^{-u}$, hence $f$ and $g$, and $e^{2\pi\sqrt{-1}\kappa'u}$ is a primitive $\nu$-th root of unity. It multiplies each power $f^r$ by a constant, so by uniqueness it fixes $g-\sum c_rf^r$. Hence every coefficient of $f$, and the leading coefficient $Q/P$, is multiplied by a constant when $\eta$ is multiplied by a $\nu$-th root of unity. So the roots of $P$ are permuted as stated, $P\in\eta^{e}\C[\eta^\nu]$ and $Q\in\eta^{h}\C[\eta^\nu]$ for some $e$ and $h$. If $\nu>1$ and $Q(0)\ne0$, then both terms on the left of \eqref{eq:Q} lie in $\eta^{e-1}\C[\eta^\nu]$ and the right side in $\eta^{e}\C[\eta^\nu]$, which is impossible. So $Q(0)=0$, the zero is simple, and $Q\in\eta\,\C[\eta^\nu]$.
\end{proof}

At height $-1$ we have $m=k+l$, $\lambda=2/(k+l)$ and $P$ a constant times $\eta^l(\eta-1)^k$, so \cref{lem:subtract} gives $2l/(k+l)\ne1$, that is, $k\ne l$. Hence $k>l$.

The groups, the substitutions $y=\phi(w)+\eta\,w^{-u}$ and \eqref{eq:identity} are Moh's discs, $\pi$-roots and Jacobian condition at a $\pi$-root \cite[\S1, Prop.~4.1]{Moh83}; \eqref{eq:bracket} is \cite[Lemma~3.4]{Zoladek} in our chart, the decomposition in \cref{lem:subtract} is Żołądek's quasi-Puiseux expansion, after Heitmann \cite[Def.~3.7, Lemma~3.9]{Zoladek}, and it has the form of \cite[Props.~4.1, 4.2 and~4.6]{Sigray}. Written for $\chi$, \eqref{eq:Q} is, up to normalization, the identity of \cite[Prop.~8.1(iv)]{Sigray}, and we define $M$ below by the formula of \cite[Prop.~8.1(v)]{Sigray}. At such a height we write $S$, $Q$, $b=\deg Q$, $i$, $\chi$, $a=\deg\chi$, $M=\gcd(a,b)$ and $\rho=a/b$, with the subscript of the vertex when needed, and $j=\deg P=ia$ for the size of the group. At a split $Q$ has at least two zeros, so $b=\lambda j\ge2$ and $\rho=1/(\lambda i)$.

A height with $u<1$ and $m>0$ is \emph{descending} if $\lambda j>1$, that is, $m<(1-u)j$. So every split with $u<1$ is descending, as $b=\lambda j\ge2$ there. Leaving a split through a root of $\chi$ of multiplicity $q$, the group has $iq$ members until the next split, and $m-(1-u)iq$ does not change along this edge, since $m$ decreases with slope $-iq$. We call the edge a \emph{descending direction} if $\lambda iq>1$, that is, $q>\rho$, and a \emph{side} if $q<\rho$; equality is excluded by \cref{lem:subtract}. Along a descending direction $(1-u)iq>m$, so $u<1$ while $m\ge0$. At a split with $u<1$ some root of $\chi$ has multiplicity greater than $\rho$, for otherwise every root of $\chi$ would have multiplicity less than $a/b$, and since $Q$ vanishes at each of them, $\chi$ has at most $b$ distinct roots, so $a<a$. The roots of $\chi$ in a descending direction form one orbit under multiplication by $\nu$-th roots of unity: the root $0$, or $\nu$ nonzero roots. We identify the directions of one orbit.

\section{Pole vertices}\label{sec:poles}

At height $-1$ the leading coefficients are $P$ and $R$ with $R$ a constant times $P^{\beta/\alpha}$, by \cref{sec:normal}, and $n/m=\beta/\alpha$. While $m>0$ and $m+n>1-u$ along a root, \eqref{eq:bracket} keeps $R$ a constant multiple of $P^{n/m}$. Between two splits $P$ is a constant times $(\eta-\zeta)^{j}$, so $m$ and $n$ decrease with slopes $j$ and $jn/m$, and $n/m$ stays equal to $\beta/\alpha$. As $R$ is a polynomial and $\alpha$ is prime to $\beta$, $P$ is then a constant times an $\alpha$-th power, so every group that leaves such a height has a multiple of $\alpha$ members. A \emph{pole vertex} is the first height on a path where $m+n=1-u$ with $m>0$. We stop each path at its first pole vertex, or where $m$ reaches $0$ if it meets none, and take directions only at the splits before the stop.

\begin{proposition}\label{prop:pole}
Let $G$ be a pole vertex. Then $u<1$, \eqref{eq:identity} holds, $P$ and $R$ have simple roots and no common root, and $(\kappa m,\kappa n)=t(\alpha,\beta)$ and $(\deg P,\deg R)=s(\alpha,\beta)$ for positive integers $t$ and $s$; in particular $G$ is a split. In \cref{lem:subtract} at $G$, $S=\emptyset$, $i=1$, $Q=PR$, $a=s\alpha$, $b=s(\alpha+\beta)$, $M=s$ and $\kappa(1-u)=t(\alpha+\beta)$. Each root $\zeta$ of $P$ lies on a single root of $f-A$, which gives a point of $\Gamma$ where $w$ has pole order $\kappa$ if $\zeta\ne0$ and $\kappa/\nu$ if $\zeta=0$, and $g$ has a pole of order $t\beta$ or $t\beta/\nu$ respectively. Every pole of $g$ on $\Gamma$ arises in this way, and \eqref{eq:count} holds \cite[Props.~5.5--5.8]{Sigray}. If $\nu>1$, then $\nu$ divides one of $s\alpha$ and $s\beta$, the other is $1$ modulo $\nu$, and $\nu$ is prime to $s$ and divides $\alpha$ or $\beta$.
\end{proposition}

\begin{proof}
Since $m,n>0$, $u<1$, and \eqref{eq:bracket} with $\Phi=g$ is \eqref{eq:identity}. At a root of $P$ the left side of \eqref{eq:identity} is $-nP'R$, and at a root of $R$ it is $mPR'$, so the roots are simple and disjoint. Just before $G$ the degrees $m$ and $n$ decrease with slopes $j$ and $(\beta/\alpha)j$, where $j$ is the size of the group; these slopes are the degrees of $P$ and $R$, and $j$ is a multiple of $\alpha$. So $(\deg P,\deg R)=s(\alpha,\beta)$ with $s=j/\alpha$, and $P$ has $s\alpha\ge2$ simple roots. The integers $\kappa m$ and $\kappa n$ are in the ratio $\alpha:\beta$, which gives $t$. As $n=1-u-m$, the subtraction of \cref{lem:subtract} is empty, $Q=PR$, $\lambda=(\alpha+\beta)/\alpha$, and the values of $a$, $b$, $M$ and $\kappa(1-u)=\kappa(m+n)$ follow.

A simple root $\zeta$ of $P$ lifts to a unique root of $f-A$ with the truncation of $G$ and coefficient $\zeta$ at height $u$, and along it $g=w^n(R(\zeta)+o(1))$ with $R(\zeta)\ne0$. A continuation fixes this root as soon as it fixes the truncation and $\zeta$. The truncation has $\kappa/\nu$ conjugates, and the continuations fixing it multiply $\eta$ by the $\nu$-th roots of unity, so the root has $\kappa$ conjugates if $\zeta\ne0$ and $\kappa/\nu$ if $\zeta=0$. This is the pole order of $w$ at its point, and multiplying by $n=t\beta/\kappa$ gives that of $g$. On a path that meets no pole vertex, $m+n>1-u$ while $m>0$, so $n/m=\beta/\alpha$ and $n=0$ where $m$ reaches $0$: $g$ is finite there. Thus the poles of $g$ are the points over the pole vertices. The conjugates of $G$ carry $(\kappa/\nu)s\alpha$ roots, each contributing $n=t\beta/\kappa$ to the pole order of $g$, and adding over the pole vertices gives \eqref{eq:count}, the degree of $g$ on $\Gamma$ being $d$.

Let $\nu>1$. By \cref{lem:subtract}, $P\in\eta^{e}\C[\eta^\nu]$ and $R\in\eta^{e'}\C[\eta^\nu]$, and $e,e'\in\{0,1\}$ as the roots are simple. If $P(0)$ and $R(0)$ were both nonzero, then $P'(0)=R'(0)=0$ and the left side of \eqref{eq:identity} would vanish at $0$, and if both were zero it would vanish there too. So exactly one of $P$ and $R$ vanishes at $0$, simply. The other has degree divisible by $\nu$, and the one vanishing at $0$ has degree $1$ modulo $\nu$. A common prime of $\nu$ and $s$ would divide both degrees, so $\nu$ is prime to $s$, and it divides $\alpha$ or $\beta$.
\end{proof}

\begin{lemma}\label{lem:descend}
Every descending direction leads to at least one pole vertex, and a direction that is not descending leads to none. On a path that meets no pole vertex, $m$ reaches $0$ at a height greater than $1$. There is no pole vertex on the $x$-side, and every pole vertex lies on a path through the group of the $y$-side at height $0$, which is descending, with $m=l$ and $j=k$.
\end{lemma}

\begin{proof}
At a pole vertex $m<1-u\le(1-u)j$, so it is descending. At a height with $u<1$ and $m>0$ that is not descending, $\lambda j<1$, so $\lambda j'<1$ for the multiplicity $j'\le j$ of every root of $P$, and no later height with $u<1$ and $m>0$ is descending. On a path that meets no pole vertex, $n=0$ where $m$ reaches $0$, by the proof of \cref{prop:pole}; there \eqref{eq:bracket} with $\Phi=g$ gives $0\ge1-u$, and $u=1$ would give $0=c$, so $u>1$. Along a descending direction $u<1$ while $m\ge0$, so the path meets a split or a pole vertex before $m$ reaches $0$. A split reached in this way other than a pole vertex has $u<1$, hence a descending direction, and the tree is finite. At height $-1$, $\lambda=2/(k+l)$, and the roots $0$ and $1$ of $P$ have multiplicities $l$ and $k$ with $\lambda l<1<\lambda k$. On the $y$-side $x$ is bounded, so all $k$ roots share the truncation $w$ of $y$ at height $0$, and substituting $y=w+\eta$ gives $m=l$ and $\deg P=k$ from the monomial $x^ky^l$; here $\lambda k=k/l>1$.
\end{proof}

The group of the $y$-side at height $0$ is a vertex of the tree even when it is not a split; we call it the \emph{base}. The \emph{terminal split} is the first split on the $y$-side, the base itself if it splits. If the base is not a split, we also take its sole direction: there $\chi$ has one root, of multiplicity $q=k/i$, and $\lambda iq=k/l>1$, so the direction is descending, though $q=\rho$ if $b=1$. By \cref{lem:descend} every pole vertex is reached from the base along descending directions, and we follow these paths back from the pole vertices.

\section{From the poles to the base}\label{sec:edges}

\subsection{Along an edge}
In \S\S5.1--5.4 the splits are those on the paths from the base to the pole vertices, not the split at height $-1$; the sides of such a split are not followed, but their multiplicities enter its numbers. For a split or the base $F$, other than a pole vertex, and a descending direction at $F$, we choose a root $\zeta$ of $\chi_F$ in its orbit. The \emph{next split} is the first split on the roots of $f-A$ that have the truncation of $F$ and the coefficient $\zeta$ at its height, possibly a pole vertex. Its group consists of all these roots, since there is no split before it.

\begin{lemma}\label{lem:edge}
Let $F$ be a split or the base, other than a pole vertex, and let $G$ be the next split along a descending direction at $F$ through a root of $\chi_F$ of multiplicity $q$. Then $j_G=i_Fq$, ${S_G=S_F\cap(\lambda_G-1,\infty)}$ with the same constants $c_r$, for the determinations of the powers $P_G^r$ carried from $F$ in the proof, and $\lambda_G-1\in S_F$. In particular $q$ divides $M_G$.
\end{lemma}

The divisibility is \cite[Statement~8.4]{Sigray}.

\begin{proof}
Let $u<U$ be the heights of $F$ and $G$, let $\zeta$ be the chosen root of $P_F$, of multiplicity $j=i_Fq$, and put $Z=y-\phi_G(w)$, where $\phi_G$ is the truncation of $G$. For a monomial $w^eZ^h$ and $u\le v\le U$ let $\mathrm{wt}_v=e-vh$, its degree after the substitution $Z=\xi w^{-v}$. For $u<v<U$, in the product $f-A=\prod_s(y-y_s)$ exactly the $j$ factors of the group of $G$ have the leading monomial $Z$ at weight $v$, and the others have leading terms independent of $Z$. So $f$ has a unique leading monomial $L_0=C_0w^{m_F+uj}Z^j$, its degree is $m(v)=m_F-(v-u)j$, also at $v=u$ and $v=U$, and $j_G=j$. Put
\[
\theta(v)=\frac{1-v}{m(v)}-1,\qquad\text{so that}\qquad\theta'(v)=\frac{(1-u)j-m_F}{m(v)^2}>0,
\]
the inequality because the direction is descending. Thus $\theta(u)=\lambda_F-1$, $\theta(U)=\lambda_G-1$, and by \eqref{eq:bracket} the remainder of \cref{lem:subtract} at a rational height $v$ has degree $\theta(v)m(v)=1-v-m(v)$.

Let $\Phi=g-\sum_{r\in S_F}c_rf^r$ be the remainder at $F$, and expand each $f^r$ about $L_0^r$ by the binomial series, the constant in $L_0^r$ being the coefficient of $\xi^{jr}$ in $P_F(\zeta+\xi)^r$; $L_0^r$ has an integral power of $Z$ since $jr=qi_Fr\in\mathbb{Z}$. Every monomial of $f/L_0-1$ has weight at most $0$ at $u$ and at $U$, and less than $0$ at one of them, since two weights determine a monomial. So the pairs of losses of weight at $u$ and at $U$ of products of such monomials lie in a discrete subset of $[0,\infty)^2$, and each pair arises from finitely many products. These expansions lie in the ring of formal sums of monomials $w^eZ^h$, with $e\in N^{-1}\mathbb{Z}$ for a fixed $N$ and $h\in\mathbb{Z}$, supported in a translate of the cone where $\mathrm{wt}_u\le0$ and $\mathrm{wt}_U\le0$: products are defined there, as this cone contains no line, and for $u<v<U$ only finitely many monomials of a sum have $\mathrm{wt}_v$ above a given bound, as $\mathrm{wt}_v$ is a positive combination of $\mathrm{wt}_u$ and $\mathrm{wt}_U$. Substituting $Z=\xi w^{-u}$ maps this ring to series in $w$ with coefficients in $\C((\xi))$, since $h$ is bounded below where $\mathrm{wt}_u$ is fixed, and substituting $Z=\xi w^{-U}$ maps it to series with coefficients in $\C((\xi^{-1}))$, since $h$ is bounded above where $\mathrm{wt}_U$ is fixed; these ring homomorphisms group the monomials by $\mathrm{wt}_u$ and by $\mathrm{wt}_U$. In either image the series obtained from $f^r$ is an $r$-th power of $f$ with the leading coefficient chosen at $F$, and such a power is unique; at $G$ we take for $P_G^r$ the leading coefficient of this power. In the chart of $F$, $\eta=\zeta+\xi$ plus lower powers of $w$, so no monomial of $\Phi$ has weight above $\theta(u)m_F$ at $u$, and those of this weight form $Q_F(\zeta+\xi)/P_F(\zeta+\xi)$, whose lowest power of $\xi$ is $\xi^{1-j}$, as $Q_F$ vanishes simply at $\zeta$. The corresponding monomial has weight $\theta(v)m(v)$ for every $v$, both being affine in $v$ with slope $j-1$.

No monomial of $\Phi$ has weight above $\theta(v)m(v)$ at any $v\in[u,U]$. Otherwise this happens on an open set of $v$, so at an irrational $v$, where $\Phi$ has a unique leading monomial $w^eZ^h$. Since $dw\wedge dZ=dx\wedge dy$, the Jacobian determinant of $f$ and $\Phi$ in $(w,Z)$ is $\{f,\Phi\}=c$, while its candidate leading term is $(m_F+uj)h-je$ times a monomial of weight ${m(v)+\mathrm{wt}_v(w^eZ^h)+v-1>0}$. So $(m_F+uj)h=je$, the weight of $w^eZ^h$ at $v$ is $(h/j)m(v)$, and $h/j>\theta(v)>\theta(u)$. Then its weight at $u$ is $(h/j)m_F>\theta(u)m_F$, a contradiction.

So $\Phi$ has degree $\theta(U)m_G=1-U-m_G$ at $G$, and its leading coefficient there has degree $1-j$ in $\xi$: the monomial with $\xi^{1-j}$ above attains this weight, and a monomial with a larger power of $Z$ and the same weight at $U$ would exceed $\theta(v)m(v)$ just before $U$. Now $f^r$ has degree $rm_G$ at $G$, so $g=\sum_{r\in S_F,\,r>\theta(U)}c_rf^r+\Phi'$, where $\Phi'=\Phi+\sum_{r\in S_F,\,r\le\theta(U)}c_rf^r$ has degree at most $\theta(U)m_G$. By the uniqueness in \cref{lem:subtract}, $S_G=S_F\cap(\theta(U),\infty)$ with the same constants, and $\Phi'$ is the remainder at $G$; its leading coefficient $Q_G/P_G$ has degree $b_G-j$ at infinity. If ${\theta(U)\notin S_F}$, this leading coefficient is that of $\Phi$, so $b_G=1$. But $G$ is a split, so $b_G\ge2$; a pole vertex counts here, as $P_G$ has $s\alpha\ge2$ simple roots and $Q_G=P_GR_G$ by \cref{prop:pole}. So $\lambda_G-1=\theta(U)\in S_F$. Hence $i_G$ divides $i_F$ and $i_F\lambda_G$ is an integer, so $q=j/i_F$ divides $a_G=j/i_G$ and $b_G=\lambda_Gj$.
\end{proof}

\begin{corollary}\label{cor:prop}
\begin{enumerate}
\item If a split $F$ has exactly one descending direction and its multiplicity is $q=1$, then $F$ has no side, $\chi_F$ has a single orbit of $\nu_F\ge2$ simple nonzero roots, $a_F=\nu_F$ and $M_F=1$.
\item If the base is not a split, its direction has $q\ge2$; if it is a split, $M\ge2$ there.
\item If every split on the descending path from the base to a split $G$, other than $G$, has exactly one descending direction, then $M\ge2$ at every split of the path, $G$ included, and $q\ge2$ on every edge of the path.
\end{enumerate}
\end{corollary}

Read toward the base, (a) and (c) say that $M=1$ propagates, as in \cite[Cor.~8.1, Prop.~8.3]{Sigray}.

\begin{proof}
(a) A side has multiplicity less than $\rho_F<q$, so there is none, and the roots of $\chi_F$ form one orbit of simple roots, nonzero because $F$ is a split. So $a_F=\nu_F\ge2$, and $b_F\equiv1\pmod{\nu_F}$ gives $M_F=1$. (b) At the base $u=0$, $\kappa=1$ and $m=l$, so $i$ divides $l<k$. If the base is not a split, $\chi$ is a power of a linear polynomial of degree $k/i\ge2$. If it is, $b=\lambda k=k/l$ and $a/b=l/i$ is an integer, so $M=b\ge2$. (c) Along the path, (b) gives $q\ge2$ on the first edge or $M\ge2$ at the base; at a split with $M\ge2$, (a) gives $q\ge2$; and by \cref{lem:edge}, $q$ divides $M$ at the next split.
\end{proof}

\begin{lemma}\label{lem:onevertex}
Two descending directions at a split lead to pole vertices that are not conjugate. If the pole shape has a single vertex $G$, then every split before $G$ has exactly one descending direction, and $s=M_G\ge2$.
\end{lemma}

\begin{proof}
A continuation taking a pole vertex reached along one direction to one reached along the other fixes the truncation of the split, and so preserves each orbit of roots of $\chi$ there. If the shape has a single vertex $G$, every descending direction at a split before $G$ leads to a conjugate of $G$ by \cref{lem:descend}, so there is only one. Then $s=M_G$ by \cref{prop:pole}, and $M_G\ge2$ by \cref{cor:prop}(c), as in \cite[Prop.~8.4]{Sigray}.
\end{proof}

\subsection{The pole shapes}
\begin{proposition}\label{prop:shapes}
If $d\le8$, the pole shape of $(f,g)$ is one of those listed for $d$ in \cref{tab:shapes}.
\end{proposition}

\begin{proof}
By \cref{prop:pole} each term $ts\alpha\beta/\nu$ of \eqref{eq:count} is an integer at least $\beta$: if $\nu$ divides $\alpha$ it is a multiple of $\beta$, and if $\nu>1$ divides $\beta$, then $s\alpha\equiv1\pmod\nu$ and $s\alpha\ge2$ give $s\alpha>\nu$. All vertices share $(\alpha,\beta)$, and a shape with a single vertex has $s\ge2$ by \cref{lem:onevertex}.

Suppose there are at least two vertices. Then $d\ge6$, and for $d\le8$ there are exactly two and $2\beta\le8$, so $(\alpha,\beta)$ is $(2,3)$ or $(3,4)$. For $(2,3)$ the possible terms are $6ts$ ($\nu=1$), $3ts$ with $s$ odd ($\nu=2$) and $2ts$ with $s\equiv2\pmod3$ ($\nu=3$). For $(3,4)$ they are $12ts$, $6ts$ with $s$ odd ($\nu=2$), $4ts$ with $s\equiv1\pmod3$ ($\nu=3$) and $3ts$ with $s\equiv3\pmod4$ ($\nu=4$). The terms at most five are $3$, from $(2,3,1,1,2)$ only, and $4$, from $(2,3,1,2,3)$ and $(3,4,1,1,3)$. So $6=3+3$, $7=3+4$ and $8=4+4$ give the shapes of \cref{tab:shapes} with two vertices.

Suppose there is one vertex, so that its term is $d$ and $s\ge2$. If $\nu$ divides $\alpha$, the term $ts(\alpha/\nu)\beta$ is a multiple of $\beta$ and at least $2\beta$, so $(\beta,d)$ is $(3,6)$ or $(4,8)$. For $(\alpha,\beta)=(2,3)$ and $d=6$, $2ts/\nu=2$ means $ts=\nu\le2$; as $s\ge2$ this is $\nu=s=2$, excluded because $\nu$ is prime to $s$. For $(3,4)$ and $d=8$, $3ts/\nu=2$ needs $\nu=3$ and $s=2$, but $s\beta=8$ is not $1$ modulo $3$. If $\nu>1$ divides $\beta$, the term $t\cdot s\alpha\cdot\beta/\nu$ is at most $8$ with $s,\alpha\ge2$, so $s\alpha\in\{4,6,8\}$. Then $\nu$ divides the prime $s\alpha-1$, so $\nu=s\alpha-1$, and $\beta<d\le8$ is a multiple of $\nu$ prime to $\alpha$. For $s\alpha=4$ this gives $s=\alpha=2$, so $\beta$ is odd, $\nu=\beta=3$ and $t=d/4$: the shapes $(2,3,1,2,3)$ at $d=4$ and $(2,3,2,2,3)$ at $d=8$. For $s\alpha=6$ it gives $\nu=\beta=5$, $t=1$ and $d=6$, with $(s,\alpha)=(3,2)$ or $(2,3)$. For $s\alpha=8$ it gives $\nu=\beta=7$, $t=1$ and $d=8$, with $(s,\alpha)=(4,2)$ or $(2,4)$.
\end{proof}

\subsection{Numbers at a split}
At a split put
\[
K=\kappa(1-u),\qquad \gamma=Ka/b,\qquad z=\frac{K(b-1)}{\nu b},\qquad \Delta=zj,\qquad J=j/M.
\]
Since $b=\lambda j=(1-u)ia/m$, we have $\gamma=\kappa m/i$, an integer by \cref{lem:subtract}, and $K$ is a positive integer. For an edge from $F$ to its next split $G$ through a root of $\chi_F$ of multiplicity $q$, let $\varepsilon=\nu_F$ if the root is $0$ and $\nu_F>1$, and $\varepsilon=1$ otherwise, so that the orbit of the root has $\nu_F/\varepsilon$ elements. At the pole vertices of \cref{tab:shapes} these numbers, given by \cref{prop:pole}, are those of \cref{tab:poles}.

\begin{table}[ht]
\caption{The pole vertices of \cref{tab:shapes}}\label{tab:poles}
\begin{tabular}{@{}cccccccc@{}}
\toprule
$(\alpha,\beta,t,s,\nu)$ & $K$ & $(a,b)$ & $M$ & $z$ & $j$ & $\Delta$ & pole orders of $g$\\
\midrule
$(2,3,1,1,2)$ & $5$ & $(2,5)$ & $1$ & $2$ & $2$ & $4$ & $3$\\
$(3,4,1,1,3)$ & $7$ & $(3,7)$ & $1$ & $2$ & $3$ & $6$ & $4$\\
$(2,3,1,2,3)$ & $5$ & $(4,10)$ & $2$ & $3/2$ & $4$ & $6$ & $3,1$\\
$(2,3,2,2,3)$ & $10$ & $(4,10)$ & $2$ & $3$ & $4$ & $12$ & $6,2$\\
$(2,5,1,3,5)$ & $7$ & $(6,21)$ & $3$ & $4/3$ & $6$ & $8$ & $5,1$\\
$(3,5,1,2,5)$ & $8$ & $(6,16)$ & $2$ & $3/2$ & $6$ & $9$ & $5,1$\\
$(2,7,1,4,7)$ & $9$ & $(8,36)$ & $4$ & $5/4$ & $8$ & $10$ & $7,1$\\
$(4,7,1,2,7)$ & $11$ & $(8,22)$ & $2$ & $3/2$ & $8$ & $12$ & $7,1$\\
\bottomrule
\end{tabular}
\end{table}

The last column follows from \cref{prop:pole}: at the first two vertices $\nu$ divides $s\alpha$ and the roots of $P$ form one nonzero orbit, and at the others $P$ has the root $0$ and one nonzero orbit.

The number $\Delta$ is the invariant of an edge from \cref{sec:tree}, made an integer. Since $K/b=\kappa m/j$, we have $\Delta=\kappa'((1-u)j-m)$, where $\kappa'=\kappa/\nu$ is the denominator of the truncation. Along an edge into a split $G$ the quantity $(1-u)j_G-m$ does not change, so $\Delta_G$ can be read off at the start of the edge, and \eqref{eq:sum} below compares $\Delta_F$ at a split $F$ with the values $\Delta_G$ at its next splits: $\Delta$ is conserved, up to a positive term that comes from the sides of $F$ and from the sizes of the orbits. On the edge into the terminal split $\kappa'=1$ and $(1-u)k-m=k-l$, which is \cref{lem:numbers}(d).

Compare part (a) of the next lemma with \cite[Prop.~9.3]{Sigray}; \crefrange{lem:single}{lem:E} parallel \cite[Statements~9.6--9.11]{Sigray}.

\begin{lemma}\label{lem:numbers}
Let $G$ be the next split after a split $F$, through a root of $\chi_F$ of multiplicity $q$, and write $K,\gamma,a,b,i,\nu$ for the numbers at $F$.
\begin{enumerate}
\item The truncation of $G$ has denominator $\kappa_G/\nu_G=\kappa_F/\varepsilon$, and $z_G=(K/\varepsilon)(1-a/(bq))$.
\item The direction is descending if and only if $Kq>\gamma$. Moreover $\Delta_G=(i/\varepsilon)(Kq-\gamma)$ and $\Delta_F=(i/\nu)(Ka-\gamma)$, which equals $i\gamma(b-1)/\nu$ and is an integer.
\item If the descending directions of $F$ have multiplicities $q_r$, factors $\varepsilon_r$ and next splits $G_r$, and $\tau$ is the sum of the multiplicities of all side roots of $\chi_F$, counting conjugates separately, then
\begin{equation}\label{eq:sum}
\Delta_F=\sum_r\Delta_{G_r}+\frac{i}{\nu}\Bigl[K\tau+\gamma\Bigl(\sum_r\frac{\nu}{\varepsilon_r}-1\Bigr)\Bigr].
\end{equation}
\item At the terminal split $z=1-l/k$ and $\Delta=k-l$. Hence $k-l\ge\Delta_F$ for every split $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The truncation of $G$ is that of $F$, plus the term of the root at height $u_F$, plus terms of exponents between $-u_G$ and $-u_F$. A term with a denominator not dividing $\kappa_F/\varepsilon$ would take several values on the group of $G$ under the continuations fixing the truncation before it, and so would give a split before $G$. As $K/b=\kappa m/j$, $z=(K-\kappa m/j)/\nu$ at any split, and with $m_G=m_F-(u_G-u_F)iq$ this gives
\[
z_G=\frac{\kappa_F}{\varepsilon}\Bigl(1-u_F-\frac{m_F}{iq}\Bigr)=\frac K\varepsilon\Bigl(1-\frac a{bq}\Bigr),
\]
because $m_F=(1-u_F)ia/b$. (b) The direction is descending if and only if $q>\rho=\gamma/K$. Next $\Delta_F=zia$ and $\Delta_G=z_Giq$ give these formulas, and $\Delta_F$ is an integer because $b\equiv1\pmod\nu$. (c) Subtract the values in (b), using $a=\sum_r(\nu/\varepsilon_r)q_r+\tau$. (d) Before the terminal split all $k$ roots of the $y$-side form one group, so its truncation has no term with a fractional exponent, $\kappa=\nu$, and its degree is $m=l-uk$. Hence $z=1-u-(l-uk)/k=1-l/k$. Every split is reached from the terminal split through descending directions, and by (c) $\Delta$ does not increase along them.
\end{proof}

\begin{lemma}\label{lem:J}
Let $G$ be the next split after a split $F$ along a descending direction. Then $i_F\ge J_G$, and if $F$ has exactly one descending direction, $J_F\ge2J_G$.
\end{lemma}

\begin{proof}
By \cref{lem:edge}, $i_F=j_G/q\ge j_G/M_G$. Also $J_F=i_Fa_F/M_F$. If $F$ has a side, then $\rho_F>1$, so $M_F$ divides $b_F<a_F$ and $a_F/M_F\ge2$. Otherwise the descending orbit is nonzero, as $F$ is a split, $a_F=q\nu_F$, and $M_F$ is prime to $\nu_F$ because $b_F\equiv1\pmod{\nu_F}$; so $M_F$ divides $q$ and $a_F/M_F\ge\nu_F\ge2$.
\end{proof}

\begin{lemma}\label{lem:onestep}
Let $F$ be a split with exactly one descending direction, of multiplicity $q$, and next split $G$, and write $K,\gamma,a,b,i,\nu$ for the numbers at $F$.
\begin{enumerate}
\item If $F$ has no side, then the root is nonzero, $\nu\ge2$, $a=q\nu$ and $b=1+e\nu$ with $e\ge1$, and $K(1+(e-1)\nu)=z_Gb$, where $1+(e-1)\nu$ is prime to $b$. If $e=1$, then $z_F=z_G$, $\Delta_F=\nu\Delta_G$ and $M_F=\gcd(q,1+\nu)$.
\item If $F$ has a side, then $q\ge2$, $K>\varepsilon z_Gq/(q-1)$ and $\Delta_F\ge\Delta_G+iK$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As $F$ is a split, the orbit is nonzero and $\nu\ge2$. $Q$ vanishes at $0$ and at the $\nu$ roots of $\chi$, so $b=1+e\nu$ with $e\ge1$, and \cref{lem:numbers}(a) gives $z_G=K(1-\nu/b)$. A common divisor of $1+e\nu$ and $1+(e-1)\nu$ divides $\nu$, which is prime to $b$. If $e=1$, then $K=z_Gb$, $z_F=K/b=z_G$, $\gamma=z_Gq\nu$ and $\Delta_F=i\gamma=\nu\Delta_G$. (b) A side has multiplicity at least $1$ and less than $\rho$, so $q>\rho>1$, and by \cref{lem:numbers}(a), $\varepsilon z_Gq=K(q-\rho)<K(q-1)$. In \eqref{eq:sum}, if $\varepsilon=\nu>1$ the sides are nonzero orbits, $\tau\ge\nu$, and the last term is at least $iK$; if $\varepsilon=1$, then $\tau\ge1$ and $\gamma=K\rho>K$, and the last term is at least $(i/\nu)(K+K(\nu-1))=iK$.
\end{proof}

\begin{lemma}\label{lem:residue}
No split has a polynomial $\chi$ with exactly two distinct roots whose multiplicities $q_1,q_2$ make $(b/a)q_1$ and $(b/a)q_2$ integers.
\end{lemma}

\begin{proof}
Since $\lambda i=b/a$, dividing \eqref{eq:Q} by $P$ gives $Q'-(b/a)(\chi'/\chi)Q=C$. With $\chi$ a constant times $(\eta-\zeta_1)^{q_1}(\eta-\zeta_2)^{q_2}$ and $e_r=(b/a)q_r$, this reads $(Q\Pi)'=C\Pi$ with ${\Pi=(\eta-\zeta_1)^{-e_1}(\eta-\zeta_2)^{-e_2}}$. The right side has residue $C\binom{-e_2}{e_1-1}(\zeta_1-\zeta_2)^{1-e_1-e_2}\ne0$ at $\zeta_1$, while the derivative of a rational function has none.
\end{proof}

\subsection{The last split before a pole vertex}
Every pole vertex $G$ in \cref{tab:poles} has $z_G>1$, while the terminal split has $z<1$, so $G$ has a closest preceding split $F$, the split before $G$ on its path. If the pole shape has two vertices, the \emph{merge} is the split where the paths to them part, and the \emph{arm} of a vertex is the set of splits strictly between the merge and the vertex. By \cref{lem:descend} and \cref{lem:onevertex}, each split before the merge and each arm split has exactly one descending direction, and the merge has two; so by \cref{cor:prop}(c) every split up to and including the merge has $M\ge2$, and every edge before the merge has $q\ge2$. The next splits after the merge are those along its two descending directions. \Cref{fig:tree} shows the tree in the exceptional case of \cref{prop:EE}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,dot/.style={circle,fill,inner sep=1.5pt}]
\draw[->] (-3,-0.3) -- (-3,3.6) node[above] {$u$};
\foreach \yy in {0,1,1.9,3} \draw (-3.08,\yy) -- (-2.92,\yy);
\node[left] at (-3.1,0) {$-1$};
\node[left] at (-3.1,1) {$0$};
\node[left] at (-3.1,1.9) {$1/5$};
\node[left] at (-3.1,3) {$2/3$};
\node[dot,label=right:{$50$ roots}] (r) at (0,0) {};
\node[dot,label=right:{base, $40$ roots, $m=10$}] (b) at (1,1) {};
\node[dot,label=right:{$F$: $K=4$, $b=16$, $\Delta=30$}] (F) at (1,1.9) {};
\node[dot,label=above:{$(2,3,1,2,3)$}] (G1) at (-0.4,3) {};
\node[dot,label=above:{$(2,3,1,2,3)$}] (G2) at (2.4,3) {};
\draw (r) -- (b) -- (F);
\draw (r) -- (-1.4,0.7) node[above] {$x$-side, $10$ roots};
\draw (F) -- node[pos=0.7,below left] {$q=2$} (G1);
\draw (F) -- node[pos=0.7,below right] {$q=2$} (G2);
\end{tikzpicture}
\caption{The tree of two copies of $(2,3,1,2,3)$ with $(k,l)=(40,10)$, the exceptional case of \cref{prop:EE}; heights are not to scale. The base is not a split, the merge $F$ is the terminal split, and the arms are empty. Each edge from $F$ stands for an orbit of five conjugate groups of four roots, and over each pole vertex $g$ has poles of orders $3$ and $1$.}\label{fig:tree}
\end{figure}

\begin{lemma}\label{lem:single}
Let $G$ be the pole vertex of a shape of \cref{tab:shapes} with one vertex, and $F$ its closest preceding split. Then $F$ has one descending direction, with $q\ge2$, and $M_F\ge2$. Moreover:
\begin{enumerate}
\item for $(2,5,1,3,5)$, $\Delta_F\ge14$;
\item for $(3,5,1,2,5)$, $\Delta_F\ge18$;
\item for $(4,7,1,2,7)$, $\Delta_F\ge24$.
\end{enumerate}
If $F$ reaches $G$ through the root $0$ and $\nu_F>1$, then $K_F>2\nu_F$ in (a) and $K_F>3\nu_F$ in (b) and (c).
\end{lemma}

\begin{proof}
The first statement follows from \cref{lem:onevertex} and \cref{cor:prop}(c). In (a), $q$ divides $M_G=3$, so $q=3$, $i=2$ and $z_Gq=4$. Without a side, \cref{lem:onestep}(a) gives ${3K(1+(e-1)\nu)=4b}$, so $1+(e-1)\nu$ divides $4$; this leaves $e=1$, where $\Delta_F=\nu\Delta_G\ge16$, and $(\nu,e)=(3,2)$, where $b=7$ and $K=7/3$. With a side, \cref{lem:onestep}(b) gives $K>2\varepsilon$, so $K\ge3$ and $\Delta_F\ge8+2K\ge14$. In (b) and (c), $q=2$, $z_Gq=3$, and $i=3$ or $4$. Without a side, $2K(1+(e-1)\nu)=3b$, so $e=1$ or $(\nu,e)=(2,2)$, where $b=5$ and $K=5/2$; so $\Delta_F=\nu\Delta_G\ge18$ or $24$. With a side, $K>3\varepsilon\ge3$, and $\Delta_F\ge\Delta_G+4i$, which is $21$ or $28$. If the root is $0$ with $\nu_F>1$, then $\varepsilon=\nu_F$ and $F$ has a side, since a split has a nonzero root; so the bounds on $K_F$ are those of \cref{lem:onestep}(b).
\end{proof}

\begin{lemma}\label{lem:S1}
Let $G=(2,3,2,2,3)$ be the pole vertex of its shape, and $F$ its closest preceding split. Then $F$ reaches $G$ through a nonzero root, $K_F\ge7$ and $\Delta_F\ge36$.
\end{lemma}

\begin{proof}
By \cref{lem:single}, $q\ge2$, and $q$ divides $M_G=2$ by \cref{lem:edge}, so $q=2$, $i=2$, every side is simple, and \cref{lem:numbers}(a) reads $K(1-a/(2b))=3\varepsilon$. We go through the possible roots of $\chi_F$; a side forces $b<a$.
\begin{enumerate}[(i)]
\item $\nu=1$: $\chi$ has the double root and $n\ge1$ simple roots, $a=n+2$, and $Q$ vanishes at $n+1$ points, so $b=a-1$ and $M_F=1$.
\item $\nu>1$ and the double root is $0$: the other roots form $n\ge1$ nonzero orbits, $a=2+n\nu$, and $b\equiv1\pmod\nu$ with $b\ge1+n\nu$, so again $b=a-1$ and $M_F=1$.
\item $\nu>1$, the double orbit is nonzero and there is no side: by \cref{lem:onestep}(a), ${K(1+(e-1)\nu)=3b}$, so $e=1$, or $(\nu,e)=(2,2)$ with $a=4$, $b=5$ and $M_F=1$. For $e=1$, $K=3(1+\nu)$, $M_F=\gcd(2,1+\nu)$, so $\nu$ is odd, and $\Delta_F=12\nu\ge36$.
\item $\nu>1$, the double orbit is nonzero, and the sides are $0$ with multiplicity $h\in\{0,1\}$ and $n$ nonzero orbits, $h+n\ge1$: then $a=(2+n)\nu+h$, and $Q$ vanishes at $0$ and on $1+n$ orbits, so $b=1+(1+n)\nu$, and $a-b=\nu+h-1$. If $h=1$, then $\gcd(a,b)$ divides $\nu$ and is prime to $\nu$, so $M_F=1$. So $h=0$, $n\ge1$, $K=6b/(2+n\nu)>6$, and
\[
\Delta_F=\frac{2Ka(b-1)}{\nu b}=\frac{12(1+n)(2+n)\nu}{2+n\nu}\ge12(2+n)\ge36,
\]
since $(1+n)\nu\ge2+n\nu$.
\end{enumerate}
As $M_F\ge2$, only (iii) with $e=1$ and (iv) with $h=0$ remain, and in both $K_F>6$.
\end{proof}

\begin{lemma}\label{lem:S2}
Let $G=(2,7,1,4,7)$ be the pole vertex of its shape, and $F$ its closest preceding split. Then $\Delta_F\ge17$, and if $F$ reaches $G$ through the root $0$ with $\nu_F>1$, then $K_F>5\nu_F/3$.
\end{lemma}

\begin{proof}
Here $q\in\{2,4\}$, $i=8/q$, and \cref{lem:numbers}(b) reads $Kq-\gamma=5\varepsilon q/4$. Let $E=\Delta_F-10$, which by \eqref{eq:sum} is $(i/\nu)[K\tau+\gamma(\nu/\varepsilon-1)]$; a side forces $\gamma>K$.

If $q=2$, then $i=4$ and $2K-\gamma=5\varepsilon/2$, so $\varepsilon$ is even, $\varepsilon=\nu\ge2$, the root is $0$, and the other roots form side orbits, $\tau=\nu\tau'$ with $\tau'\ge1$. Then $\gamma>K$ gives $K>5\nu/2\ge5$, and $E=4K\tau'\ge24$.

Let $q=4$, so $i=2$ and $4K-\gamma=5\varepsilon$. If $\varepsilon=\nu\ge2$, the root is $0$, the sides are nonzero orbits, $\tau=\nu\tau'$, $\gamma>K$ gives $K>5\nu/3>3$, and $E=2K\tau'\ge8$. Let $\varepsilon=1$. Without a side, \cref{lem:onestep}(a) gives $4K(1+(e-1)\nu)=5b$, so $1+(e-1)\nu$ divides $5$: $e=1$ and $\Delta_F=\nu\Delta_G\ge20$, or $(\nu,e)$ is $(4,2)$ or $(2,3)$, where $K=9/4$ or $7/4$. With a side, $\gamma=4K-5>K$, so $K\ge2$.
\begin{enumerate}[(i)]
\item $\nu=1$: $E=2K\tau$. If $K\ge4$, $E\ge8$. If $K=3$ or $2$, then $\gamma=7$ or $3$, and $\tau=1$ would give $a=5$ and $b=Ka/\gamma=15/7$ or $10/3$; so $\tau\ge2$ and $E\ge8$.
\item $\nu\ge2$: $E=2K\tau/\nu+2\gamma(1-1/\nu)\ge\gamma$. If $K\ge3$, $E\ge\gamma\ge7$. If $K=2$, then $\gamma=3$, $\rho=3/2$, the sides are simple, $\tau=h+n\nu$ with $h\in\{0,1\}$, and $E=6+(4\tau-6)/\nu$. If $n\ge1$, $E\ge10-6/\nu\ge7$. If $n=0$ and $h=1$, then $a=4\nu+1$ and $3b=2(4\nu+1)$, which with $b\equiv1\pmod\nu$ gives $3\equiv2\pmod\nu$, impossible.
\end{enumerate}
So $E\ge7$ in every case.
\end{proof}

\begin{lemma}\label{lem:E}
Let $F$ be a split with exactly one descending direction whose next split is a pole vertex $G=(2,3,1,2,3)$.
\begin{enumerate}
\item $\Delta_F\ge18$ and $J_F\ge6$.
\item If $F$ reaches $G$ through the root $0$ and $\nu_F>1$, then $K_F>3\nu_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
Here $q$ divides $M_G=2$ and $i=4/q$.

\emph{No side.} By \cref{lem:onestep}(a), $2K(1+(e-1)\nu)=3b$, so $1+(e-1)\nu$ divides $3$, and $(\nu,e)=(2,2)$ would give $K=5/2$. So $e=1$, $K=3(1+\nu)/2$, $\nu$ is odd and at least $3$, $\Delta_F=6\nu\ge18$ and $j_F=4\nu$. Since $1+\nu$ is even, $M_F=\gcd(q,1+\nu)=q$, and $J_F=4\nu/q\ge6$.

\emph{A side.} A side has multiplicity at least $1$ and less than $\rho<q\le2$, so $q=2$, $i=2$, the sides are simple and $1<\rho<2$. As $M_F$ divides $a$ and $b<a$, and $M_F=a/2$ would give $\rho=2$, we have $a/M_F\ge3$ and $J_F=2a/M_F\ge6$. \Cref{lem:numbers}(b) gives $2K-\gamma=3\varepsilon$, and $\gamma>K$ gives $K>3\varepsilon$. Let $E=\Delta_F-6=(2/\nu)[K\tau+\gamma(\nu/\varepsilon-1)]$.
\begin{enumerate}[(i)]
\item $\nu=1$: $\chi$ has the double root and $\tau$ simple roots, so $a=\tau+2$ and $b=\tau+1$. Then $\gamma b=Ka$ reads $(2K-3)(\tau+1)=K(\tau+2)$, that is, $K\tau=3\tau+3$, and $E=2K\tau=6\tau+6\ge12$.
\item The root is $0$ and $\nu\ge2$: the sides form nonzero orbits, so $\tau=\nu\tau'$ with $\tau'\ge1$, and $E=2K\tau'\ge2K>6\nu\ge12$.
\item The root is nonzero and $\nu\ge2$: then $K\ge4$, $\gamma=2K-3\ge5$ and $E\ge2K\tau/\nu+\gamma$. If there is a nonzero side orbit, $\tau\ge\nu$ and $E\ge2K+\gamma\ge13$. Otherwise the only side is the simple root $0$, $a=2\nu+1$ and $b=1+\nu$, and $\gamma b=Ka$ gives $K=3+3\nu\ge9$, so $E\ge\gamma\ge15$.
\end{enumerate}
So $E\ge12$, which proves (a), and (b) is the bound $K>3\varepsilon$.
\end{proof}

\begin{lemma}\label{lem:twoR1}
Let $G$ be one of two pole vertices of a shape of \cref{tab:shapes}, with $(M_G,z_G)=(1,2)$, that is, $(2,3,1,1,2)$ or $(3,4,1,1,3)$.
\begin{enumerate}
\item Every split on the arm of $G$ reaches $G$ with $q=1$, has no side, and has $a=\nu\ge2$, $b=1+\nu$ and $(M,z)=(1,2)$; its group has $\nu$ times as many roots as that of its next split.
\item If both vertices have $(M,z)=(1,2)$, the merge has two nonzero orbits of simple roots and no side, $(\nu,a,b,K)=(3,6,10,5)$, $(M,z)=(2,3/2)$, $j=6i$ and $\Delta=9i$, where $i\ge j_G$ is the number of roots in each group after the merge. Moreover $k-l\ge18i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction from $G$: the next split has $M=1$, so $q=1$ by \cref{lem:edge}, and \cref{cor:prop}(a) gives no side, $a=\nu\ge2$ and $M=1$. By \cref{lem:onestep}(a), $K(1+(e-1)\nu)=2b$, so $1+(e-1)\nu$ divides $2$, which forces $e=1$; so $b=1+\nu$, $z=2$, and $j=ia=i\nu$ while the next split has $iq=i$ roots.

(b) Both next splits have $M=1$, so both multiplicities are $1$, there is no side, and $\chi$ has exactly two orbits of simple roots. By \cref{lem:numbers}(a), $K(1-\rho)=2\varepsilon$ for both, so the two values of $\varepsilon$ agree, and as both orbits cannot be the root $0$, $\varepsilon=1$. If $\nu=1$, then $a=2$, $b$ is even because $M\ge2$, and \cref{lem:residue} with $q_1=q_2=1$ excludes the split. So $\nu>1$, both orbits are nonzero, $a=2\nu$, and $b$ is even. \Cref{lem:numbers}(b) gives $K-\gamma=2$, so $\gamma b=Ka$ reads $(K-2)b=2\nu K$. As $b$ is prime to $\nu$, $b$ divides $2K$; writing $2K=bt'$ we get $K-2=\nu t'$ and $t'(b-2\nu)=4$, with $b$ even and $b\equiv1\pmod\nu$. Now $t'=1$ gives $\nu=3$, $b=10$, $K=5$; $t'=2$ gives $\nu=1$; and $t'=4$ gives $b=2\nu+1$, which is odd. Then $z=3/2$, $M=2$, the groups after the merge have $iq=i$ roots, at least $j_G$ by (a), $j=6i$ and $\Delta=9i$.

As $z>1$, the merge is not the terminal split. The split $F$ before it has one descending direction, with $q$ dividing $2$ and $q\ge2$, so $q=2$ and $i_F=3i$. By \cref{lem:onestep}, without a side $2K_F(1+(e-1)\nu_F)=3b_F$ forces $e=1$, as $(\nu_F,e)=(2,2)$ gives $K_F=5/2$, so $\Delta_F=\nu_F\cdot9i\ge18i$; with a side $K_F>3$ and $\Delta_F\ge9i+4\cdot3i=21i$. So $k-l\ge\Delta_F\ge18i$ by \cref{lem:numbers}(d).
\end{proof}

\begin{lemma}\label{lem:sevenmerge}
In the shape $(2,3,1,1,2)+(2,3,1,2,3)$, write $G_1$ and $G_2$ for the next splits after the merge toward $(2,3,1,1,2)$ and toward $(2,3,1,2,3)$, and $q$ for the multiplicity toward $G_2$. Then the merge has no side, $\rho<1$, and
\begin{equation}\label{eq:sevenmerge}
K(1-\rho)=2\varepsilon_1,\qquad q\varepsilon_2z_{G_2}=(q-1)K+2\varepsilon_1.
\end{equation}
There is no such merge with $z_{G_2}=3/2$ and $M_{G_2}\in\{1,2\}$, and neither $G_1$ nor $G_2$ is a pole vertex.
\end{lemma}

\begin{proof}
By \cref{lem:twoR1}(a), $(M_{G_1},z_{G_1})=(1,2)$, so the multiplicity toward $G_1$ is $1$, and as it is descending, $\rho<1$ and there is no side. \Cref{lem:numbers}(a) at $G_1$ and at $G_2$ gives \eqref{eq:sevenmerge}. The roots of $\chi$ are the two orbits, so $a=1+q$ if $\nu=1$, $a=\nu(1+q)$ if both orbits are nonzero, $a=1+\nu q$ if $0$ leads to $G_1$, and $a=\nu+q$ if $0$ leads to $G_2$.

Let $z_{G_2}=3/2$ and $M_{G_2}\in\{1,2\}$, so that $q$, which divides $M_{G_2}$, is at most $2$. If $q=1$, \eqref{eq:sevenmerge} gives $z_{G_2}=2\varepsilon_1/\varepsilon_2$, which is $2$, $2\nu$ or $2/\nu$, not $3/2$. If $q=2$, then $3\varepsilon_2=K+2\varepsilon_1>4\varepsilon_1$, since $K>2\varepsilon_1$ by \eqref{eq:sevenmerge}. So $0$ leads to $G_2$, $\varepsilon_2=\nu>1$, $K=3\nu-2$ and $a=\nu+2$. From $K(b-a)=2b$ we get $b-a=2(\nu+2)/(3\nu-4)$, while $b>a$ and $b\equiv1$, $a\equiv2\pmod\nu$ give $b-a\ge\nu-1$. For $\nu\ge4$ the quotient is at most $3/2<\nu-1$; for $\nu=2$ it gives $b=8$, which is even; for $\nu=3$ it gives $(a,b)=(5,7)$ and $M=1$, while the merge has $M\ge2$.

So $G_2$ is not the vertex $(2,3,1,2,3)$, and by \cref{lem:J} along the arm, $J_{G_2}\ge2\cdot J=4$, where $J=2$ at that vertex. Then $i\ge J_{G_2}\ge4$ at the merge, and $G_1$ has $i$ roots, more than the two of $(2,3,1,1,2)$.
\end{proof}

\begin{lemma}\label{lem:EEmerge}
In the shape $(2,3,1,2,3)+(2,3,1,2,3)$, if one next split after the merge is a pole vertex, so is the other, and both are reached through nonzero roots or with $\nu=1$.
\end{lemma}

\begin{proof}
Let the next splits be the pole vertex $G$, reached with multiplicity $q$, and $G'$. Then $i=4/q\le4$. If $G'$ were not a pole vertex, it would be a split on the arm of the other vertex, so $J_{G'}\ge6$ by \cref{lem:E}(a) and \cref{lem:J}, and $i\ge J_{G'}$ by \cref{lem:J}. So both are pole vertices, with $4=iq_1=iq_2$, and \cref{lem:numbers}(b) gives $Kq-\gamma=\varepsilon_r\Delta_G/i=3q\varepsilon_r/2$ for both. So $\varepsilon_1=\varepsilon_2$, and as both orbits cannot be the root $0$, $\varepsilon_1=\varepsilon_2=1$.
\end{proof}

\subsection{The \texorpdfstring{$x$}{x}-side}
Let $\Pi$ be a point of $\Gamma$ on the $x$-side, $N$ the pole order of $w$ there, $y_s$ a root through $\Pi$, and $u_\Pi$ the height where $m$ reaches $0$ along $y_s$, which is greater than $1$ by \cref{lem:descend}. For roots $y_s$ and $y_{s'}$ let $v(s,s')$ be the height where they separate, with $v(s,s)=\infty$. We write $r_x$ for the ramification of $g$ at the points of the $x$-side.

\begin{lemma}\label{lem:xside}
The function $g$ is finite at $\Pi$, with ramification index $\mu_\Pi=N(u_\Pi-1)\ge2$, and
\begin{equation}\label{eq:sixk}
k=\sum_{s'}\min\bigl(u_\Pi,v(s,s')\bigr),
\end{equation}
the sum over the $l$ roots $y_{s'}$ of the $x$-side. Hence $r_x\ge\max\bigl(\tfrac12(k-l),\,k-2l\bigr)$, and ${2p-2\ge-2d+r_\infty+r_x}$.
\end{lemma}

The index $\mu_\Pi$ is that of \cite[Prop.~7.3]{Sigray}.

\begin{proof}
Put $w=t^{-N}$ and $y=\phi(w)+\eta\,t^{Nu_\Pi}$, $\phi$ the truncation of $y_s$ at $u_\Pi$; $N$ is the denominator of $\phi$ and $u_\Pi$, as the coefficient of $y_s$ at $u_\Pi$ is nonzero and determines $y_s$ together with $\phi$, being a simple root of $P-A$. Then $f$ and $g$ are power series in $t$ with polynomial coefficients in $\eta$, as $m=n=0$, and their Jacobian determinant in $(t,\eta)$ is $-cN\,t^{\mu-1}$ with $\mu=N(u_\Pi-1)$, a positive integer. The fiber is $\eta=\eta(t)$ near $\Pi$, as the leading equation $P(\eta)=A$ has simple roots, and $t$ is a local parameter at $\Pi$. Along the fiber $dg/dt=cNt^{\mu-1}/f_\eta$ with $f_\eta$ a unit, so $g$ has ramification index $\mu$.

For \eqref{eq:sixk}, evaluate $f-A=\prod(y-y_{s'})$ at $y=y_s+\delta w^{-u_\Pi}$ with $\delta$ general. The left side has degree $0$ in $w$, each of the $k$ factors of the $y$-side has degree $1$, and a factor of the $x$-side has degree $-\min(u_\Pi,v(s,s'))$.

Suppose $\mu=1$, that is, $u_\Pi=1+1/N$. If $\phi$ has a term with a fractional exponent, let $-h_1$ be the first such exponent; then $h_1\le1-1/N$. The roots that agree with $y_s$ before $h_1$ form a group closed under continuation, in which the continuation moves the class of roots with the coefficient of $y_s$ at $h_1$ to a disjoint class of the same size; so at most $l/2$ roots of the $x$-side have $v(s,s')>h_1$. In \eqref{eq:sixk} these contribute at most $1+1/N$ each and the others at most $1-1/N$, so the sum is at most $l<k$. If $\phi$ has only integral exponents and $N>1$, the substitution $(t,\eta)\mapsto(e^{2\pi\sqrt{-1}/N}t,e^{-2\pi\sqrt{-1}/N}\eta)$ fixes $w$ and $y$, as $Nu_\Pi=N+1$, so $f(0,\eta)$ and $g(0,\eta)$ are polynomials in $\eta^N$, and their Jacobian determinant vanishes at $t=\eta=0$, against $-cN\ne0$. If $N=1$, then $y=c_0+c_1/w+\eta/w^2$. The one-form $f\,dg-cw\,dy$ is closed, hence exact, on $\C^2$. On the curve $\eta=\eta_0$, with parameter $t=1/w$, $f\,dg$ is regular at $t=0$ and $-cw\,dy$ has residue $-cc_1$, so $c_1=0$. Then on the line $y=c_0$ both $f$ and $g$ stay bounded as $w\to\infty$, so they are constant there, and their Jacobian determinant vanishes on the line.

So $\mu_\Pi\ge2$. By \eqref{eq:sixk} every term is at most $u_\Pi$, so $u_\Pi\ge k/l$ and $\mu_\Pi\ge N(k-l)/l$. The values of $N$ add up to $l$, so $\sum_\Pi\mu_\Pi\ge k-l$, and $r_x=\sum_\Pi(\mu_\Pi-1)$ is at least $\frac12\sum\mu_\Pi$ and at least $\sum\mu_\Pi-l$. The last inequality is the Riemann--Hurwitz formula for $g$, the points of the $x$-side not being poles of $g$.
\end{proof}

\section{The polynomial part of a root of \texorpdfstring{$f$}{f}}\label{sec:H}

Let $H\in\C[w,y]=\C[x,y]$ be the polynomial part of $f^{1/\alpha}$ expanded in descending powers of $y$, that is, the approximate $\alpha$-th root of $f$ \cite[\S6]{AbhyankarMoh}, where $f$ is monic in $y$ of degree $k+l$ over $\C[w]$ as in \cref{sec:tree}. Then $H$ has degree $(k+l)/\alpha$ in $y$, an integer since $\alpha$ divides $k$ and $l$, and $H$ does not change when $f$ is replaced by $f-A$, since this changes $f^{1/\alpha}$ only in degrees at most $(k+l)(1/\alpha-1)<0$. The function $H$ is not constant on $\Gamma$: for $h\in\C$ the polynomial $H-h$ is nonzero of degree less than $k+l$ in $y$, so it is not divisible by the irreducible polynomial $f-A$, which is monic of degree $k+l$ in $y$.

The groups at which the paths stop (\cref{sec:poles}), with conjugate groups counted separately, will be called the \emph{final groups}. For a final group $j$ let $u_j$, $m_j$ and $\kappa_j$ be its height, its degree and its denominator, so that $\kappa_jm_j=t\alpha$ at a pole vertex and $m_j=0$ otherwise; by \cref{sec:poles} each final group has a multiple of $\alpha$ members. Two final groups $j\ne h$ separate at a height $v_{jh}<\min(u_j,u_h)$, with $v_{jh}=-1$ if they lie on opposite sides. The final groups do not have a common $m_j$, as \cite[Thm.~1.1]{Moh83} requires; in its place, for a pole vertex $G$ with closest preceding split $F$, we use the inequality
\begin{equation}\label{eq:sep}
\kappa_G(u_G-u_F)\ge t_G.
\end{equation}
Every final group other than $G$, conjugates of $G$ included, separates from $G$ at or before $F$, since $G$ is the next split after $F$ and its group is the whole group of that edge. So \eqref{eq:sep} gives $m_G/\alpha=t_G/\kappa_G\le u_G-v_{Gh}$ for every final group $h\ne G$.

\begin{lemma}\label{lem:sep}
In each shape of \cref{tab:shapes}, \eqref{eq:sep} holds at every pole vertex.
\end{lemma}

\begin{proof}
Let $G$ be a pole vertex and $F$ its closest preceding split. By \cref{lem:numbers}(a), ${\kappa_G/\nu_G=\kappa_F/\varepsilon}$, so ${\kappa_G(u_G-u_F)=(\nu_G/\varepsilon)K_F-K_G}$, which is positive. If $\varepsilon=1$, then $\kappa_F$ divides $\kappa_G$, and $\kappa_G(u_G-u_F)$ is a positive integer, which settles the vertices with $t=1$ reached in this way. By \cref{lem:twoR1} and \cref{lem:sevenmerge} this covers $(2,3,1,1,2)$ and $(3,4,1,1,3)$: the closest preceding split is an arm split, reaching the vertex through a nonzero orbit by \cref{cor:prop}(a), or the merge of two such vertices, whose orbits are nonzero. At $(2,3,2,2,3)$, $\varepsilon=1$ and $K_F\ge7$ by \cref{lem:S1}, so $3K_F-10\ge11\ge t$.

Let $\varepsilon=\nu_F>1$. Then the bounds on $K_F$ in \cref{lem:single} give $5K_F/\nu_F-7>3$ at $(2,5,1,3,5)$, $5K_F/\nu_F-8>7$ at $(3,5,1,2,5)$ and $7K_F/\nu_F-11>10$ at $(4,7,1,2,7)$, and \cref{lem:S2} gives $7K_F/\nu_F-9>8/3$ at $(2,7,1,4,7)$. At $(2,3,1,2,3)$ the split $F$ is then not a merge, by \cref{lem:sevenmerge,lem:EEmerge}, so it has one descending direction, and \cref{lem:E}(b) gives $3K_F/\nu_F-5>4$.
\end{proof}

At a pole vertex $n/m=\beta/\alpha$, so $f^{1/\alpha}$ and $g^{1/\beta}$ both have degree $m/\alpha$ there. The next proposition shows that the polynomial part $H$ of $f^{1/\alpha}$ has degree at most $m/\alpha$ there too, when the final groups are as far apart as \eqref{eq:sep} asks.

\begin{proposition}[compare {\cite[Thm.~1.1]{Moh83}}]\label{prop:H}
Suppose that \eqref{eq:sep} holds at every pole vertex.
\begin{enumerate}
\item At a pole vertex $G$, with $\omega=w^{-1/\kappa_G}$ and $t=t_G$, $\omega^tH$ is a polynomial in $\omega$ and $\eta$.
\item $H$ is finite at the points of $\Gamma$ where $g$ is finite, and where $g$ has a pole of order $o$, $H$ is finite there or has a pole of order at most $o/\beta$. Hence $\deg_\Gamma H\le d/\beta$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix a general $A_0$ and put $L=f-A_0$, so that $H$ is the polynomial part of $L^{1/\alpha}$. For $w$ real and large and $|y|<2|w|$,
\[
H(w,y)=\frac1{2\pi\sqrt{-1}}\oint_{|y'|=2|w|}\frac{L(w,y')^{1/\alpha}}{y'-y}\,dy',
\]
with the determination of $L^{1/\alpha}$ asymptotic to $y'^{(k+l)/\alpha}$. For each final group $j$ let $c_j$ be the value of its truncation at $w$ and $D_j$ the disc of radius $\Lambda|w|^{-u_j}$ about $c_j$, with $\Lambda$ a large constant. For large $w$ these discs are disjoint, as $|c_j-c_h|$ is of order $|w|^{-v_{jh}}$, and $D_j$ contains the roots of $L$ in the group $j$ within half its radius. Each disc contains a multiple of $\alpha$ roots, so $L^{1/\alpha}$ is single valued outside the discs. On the boundary of $D_j$, $L=O(|w|^{m_j})$.

Let $y$ lie within half the radius of $D_h$. Then the integrand is holomorphic between the circle and the discs, and the contour shrinks to their boundaries. The boundary of $D_h$ contributes $O(|w|^{m_h/\alpha})$, as $|y'-y|$ is at least half the radius there. The boundary of another disc $D_j$ contributes $O(|w|^{m_j/\alpha-u_j+v_{jh}})$, which is $O(1)$ by \eqref{eq:sep} if $j$ is a pole vertex, and $o(1)$ otherwise, as then $m_j=0$. So
\[
H(w,c_h+\eta w^{-u_h})=O(|w|^{m_h/\alpha})\qquad(|\eta|\le \Lambda/2).
\]
In the chart of a pole vertex $G$, $H=\sum_ew^eh_e(\eta)$ is a finite sum with $e\in\kappa_G^{-1}\mathbb{Z}$ and $h_e\in\C[\eta]$. If $h_e\ne0$ for some $e>m_G/\alpha=t/\kappa_G$, the largest such $e$ and a point $\eta_0$ with $|\eta_0|\le \Lambda/2$ and $h_e(\eta_0)\ne0$ contradict the bound. This proves (a).

Every point of $\Gamma$ over infinity lies on a root of a final group $h$, along which $\eta$ tends to a root of modulus less than $\Lambda/2$, so $H=O(|w|^{m_h/\alpha})$ along it. If $g$ is finite there, then $m_h=0$ and $H$ is finite. At a point over a pole vertex $G$ where $w$ has pole order $n$, $H$ has pole order at most $nt/\kappa_G$, and $g$ has pole order $o=nt\beta/\kappa_G$ by \cref{prop:pole}. The last statement follows from \eqref{eq:count}.
\end{proof}

Pole orders being integers, $H$ has pole order at most $\lfloor o/\beta\rfloor$ where $g$ has a pole of order $o$. With the last column of \cref{tab:poles}, \cref{lem:sep} and the fact that $H$ is not constant on $\Gamma$, this gives the following.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:Hdeg}
If the pole shape is one of \cref{tab:shapes} with a single vertex other than $(2,3,2,2,3)$, then $H$ has degree one on $\Gamma$, and $\Gamma$ is rational. In the other shapes of \cref{tab:shapes}, $H$ has degree at most two on $\Gamma$. Its poles are simple and lie at the poles of $g$ of order $\beta$, except that for $(2,3,2,2,3)$ it may also have a pole of order at most two at the pole of $g$ of order six.
\end{corollary}

\begin{proof}[Proof of \cref{prop:small}]
By \cref{prop:shapes} there is no pole shape at degrees two, three and five, and at degree four the shape is $(2,3,1,2,3)$. Its closest preceding split has one descending direction by \cref{lem:onevertex}, so $k-l\ge18$ by \cref{lem:E}(a) and \cref{lem:numbers}(d). Here $r_\infty=2$, so \cref{lem:xside} gives $2p-2\ge-8+2+9$ and $p\ge3$, while $\Gamma$ is rational by \cref{cor:Hdeg}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:arc}
Suppose that \eqref{eq:sep} holds at every pole vertex, and that $H$ has a pole of order $t_G$ at a point of $\Gamma$ over a pole vertex $G$. Then every fiber $f=a$ contains an arc tending to infinity along which $|H|\to\infty$. Thus $H$ is not constant on at least one component of each fiber of $f$.
\end{lemma}

\begin{proof}
Let $\omega=w^{-1/\kappa_G}$ and $t=t_G$. By \cref{prop:H}(a), $\omega^tH=h(\eta)+\omega h_1(\omega,\eta)$ with polynomials $h$ and $h_1$. The point lies on the root through a root $\eta_0$ of $P_G$, and $w$ has pole order $n=\kappa_G$ or $\kappa_G/\nu_G$ there. Along this root $\omega^{-t}$ has pole order $nt/\kappa_G$ and $\eta\to\eta_0$, so the pole order $t$ of $H$ forces $n=\kappa_G$ and $h(\eta_0)\ne0$. For every $a\in\C$,
\[
w^{-m_G}(f-a)=P_G(\eta)+\omega f_1(\omega,\eta)-a\,\omega^{\kappa_Gm_G},
\]
with $f_1$ a polynomial, because $f$ is a polynomial in $w^{\pm1/\kappa_G}$ and $\eta$ whose exponents of $w$ are at most $m_G$. As $\eta_0$ is a simple root of $P_G$, the implicit function theorem gives a convergent series $\eta_a(\omega)$ with $\eta_a(0)=\eta_0$, and for $w$ real and large $y=\phi_G(w)+\eta_a(\omega)w^{-u_G}$ is an arc on $f=a$ tending to infinity. Along it $H=\omega^{-t}(h(\eta_0)+o(1))$.
\end{proof}

When $H$ has degree two on $\Gamma$, let $\sigma$ be the involution of $\Gamma$ over $H$. Its fixed points are the ramification points of $H$, and there are $2p+2$ of them by the Riemann--Hurwitz formula. The fixed field of $\sigma$ is $\C(H)$, so $g\circ\sigma=g$ if and only if $g$ is a rational function of $H$ on $\Gamma$. For a point $\Pi$ of $\Gamma$ let $o_\Pi$ be the pole order of $g$ at $\Pi$, zero if $g$ is finite there.

\begin{lemma}\label{lem:fix}
Suppose that $H$ has degree two on $\Gamma$ and that $g\circ\sigma\ne g$. Then
\[
2p+2\le\sum_\Pi\max(o_\Pi,o_{\sigma\Pi})+\#\mathcal F,
\]
where the sum runs over the points of $\Gamma$ and $\mathcal F$ is the set of poles of $g$ fixed by $\sigma$.
\end{lemma}

\begin{proof}
The function $g-g\circ\sigma$ is not zero, and its pole order at $\Pi$ is at most $\max(o_\Pi,o_{\sigma\Pi})$, so the sum bounds its number of zeros. It vanishes at every fixed point of $\sigma$ that is not a pole of $g$.
\end{proof}

\section{When \texorpdfstring{$g$}{g} is a function of \texorpdfstring{$f$}{f} and \texorpdfstring{$H$}{H}}\label{sec:function}

\begin{lemma}\label{lem:descent}
Let $H\in\C[x,y]$ and let $r\ge1$ be an integer. Suppose that for infinitely many $a\in\C$ there are coprime $N_a,D_a\in\C[Y]$ of degree at most $r$ such that $D_a(H)$ vanishes identically on no component of the fiber $f=a$, and $D_a(H)\,g=N_a(H)$ on it. Then $f$ and $H$ are algebraically independent, and $g=A(f,H)/B(f,H)$ with coprime $A,B\in\C[X,Y]$ and $B(f,H)\ne0$. If moreover the fibers $f=a$ in question are irreducible, then for all but finitely many of them $A(a,Y)/B(a,Y)=N_a/D_a$, and $\deg_YB=\deg D_a$.
\end{lemma}

\begin{proof}
Since $df$ vanishes nowhere, $f-a$ is square-free, so $f-a$ divides $N_a(H)-D_a(H)g$. Reduce $1,H,\dots,H^r,g,gH,\dots,gH^r$ modulo $f-X$, which is monic in $y$ over $\C[X,w]$, and let $T(X)$ be the matrix over $\C[X]$ of the coefficients of the remainders. Division by a monic polynomial commutes with $X\mapsto a$, so the coefficient vector of $(N_a,-D_a)$ is a nonzero element of the kernel of $T(a)$ for infinitely many $a$. Hence every $(2r+2)$-minor of $T(X)$ vanishes, and a nonzero kernel vector over $\C[X]$ gives $A_1,B_1\in\C[X,Y]$, not both zero, with $A_1(X,H)-g\,B_1(X,H)$ divisible by $f-X$. Substituting $X=f$ gives $A_1(f,H)=g\,B_1(f,H)$.

On each of our fibers $H$ is constant on no component, for otherwise $g=N_a(H)/D_a(H)$ would be constant on it, while its derivative along the fiber is $\{f,g\}=c\ne0$. So a relation $\Omega(f,H)=0$ with $0\ne\Omega\in\C[X,Y]$ is impossible, as $\Omega(a,Y)\ne0$ for all but finitely many $a$. Thus $f$ and $H$ are algebraically independent, $B_1\ne0$ and $B_1(f,H)\ne0$. Dividing $A_1$ and $B_1$ by their greatest common divisor $e$, with $e(f,H)\ne0$, gives $A$ and $B$.

For all but finitely many $a$ the leading coefficients of $A$ and $B$ in $Y$ do not vanish at $a$, and $r_0(a)\ne0$, where $0\ne r_0\in\C[X]$ lies in the ideal generated by $A$ and $B$; so $A(a,Y)$ and $B(a,Y)$ are coprime with $\deg_YB(a,Y)=\deg_YB$. On the fiber $f=a$ we have $A(a,H)D_a(H)=N_a(H)B(a,H)$, and if the fiber is irreducible, $H$ takes infinitely many values on it, so $A(a,Y)D_a(Y)=N_a(Y)B(a,Y)$.
\end{proof}

\begin{proposition}\label{prop:JD}
Let $H\in\C[x,y]$, and let $g=A(f,H)/B(f,H)$ with coprime ${A,B\in\C[X,Y]}$, $B(f,H)\ne0$ and $\deg_YB\le1$, with $f$ and $H$ algebraically independent. Then $A/B\in\C^\times Y+\C[X]$, or $H$ is constant on each component of some fiber of $f$.
\end{proposition}

\begin{proof}
Write $B=B_0(X)\Theta$ with $B_0\in\C[X]$, where $\Theta=1$ or $\Theta=\Theta_1(X)Y-\Theta_0(X)$ with $\Theta_1\ne0$ and $\gcd(\Theta_1,\Theta_0)=1$. If $B_0(a)=0$, then $A(a,H)=g\,B(a,H)=0$ on the fiber $f=a$, and $A(a,Y)\ne0$ because $X-a$ does not divide $A$. So $H$ takes finitely many values on this fiber and is constant on each of its components. Let $B_0$ be constant; we may take $B_0=1$. Applying $\{f,\cdot\}$ to $g\,B(f,H)=A(f,H)$, by the Leibniz and chain rules and $\{f,g\}=c$, gives \eqref{eq:JD}, where $D=A_Y(f,H)-g\,B_Y(f,H)$ is a polynomial; here it reads $\{f,H\}D=c\,\Theta(f,H)$.

If $\Theta=1$, then $\{f,H\}$ and $D=A_Y(f,H)$ are units of $\C[x,y]$, so $A_Y(f,H)$ is a nonzero constant. As $f$ and $H$ are algebraically independent, $A_Y$ is that constant, and ${A\in\C^\times Y+\C[X]}$.

Let ${\Theta=\Theta_1(X)Y-\Theta_0(X)}$. Then ${D\ne0}$. Suppose $D$ is not constant, and let $\mathcal C$ be an irreducible component of the curve ${D=0}$. On $\mathcal C$ we have ${\Theta(f,H)=0}$, hence ${A(f,H)=g\,\Theta(f,H)=0}$. The polynomials $A$ and $\Theta$ have finitely many common zeros, as a nonzero ${r_0\in\C[X]}$ lies in the ideal generated by $A$ and $\Theta$, and $A(a,Y)$, $\Theta(a,Y)$ are not both zero for any $a$. So $f$ and $H$ take finitely many values on $\mathcal C$ and are constant there, ${f=a}$ and ${H=h}$. Then ${\Theta_1(a)\ne0}$, since otherwise ${\Theta(a,h)=-\Theta_0(a)\ne0}$. So $\mathcal C$ is a component of the fiber ${f=a}$, on which $g$ is not constant, and ${D=A_Y(a,h)-\Theta_1(a)g}$ is not identically zero on $\mathcal C$, a contradiction. Hence $D$ is a nonzero constant $\delta$. Since ${D=A_Y(f,H)-\Theta_1(f)A(f,H)/\Theta(f,H)}$ and $f$, $H$ are algebraically independent, ${A_Y-\Theta_1A/\Theta=\delta}$, that is, ${\Theta_1A=\Theta(A_Y-\delta)}$. The polynomial $\Theta$ is irreducible, being primitive of degree one in $Y$, and it does not divide $\Theta_1$, so it divides $A$, against ${\gcd(A,B)=1}$.
\end{proof}

\begin{proposition}\label{prop:last}
Suppose that every fiber of $f$ contains an arc along which $|H|\to\infty$. Then there is no $r\ge2$ such that $g=G_a(H)$ on every general fiber $f=a$, with $G_a$ a rational function of degree $r$ that has at most one finite pole, and that one simple.
\end{proposition}

\begin{proof}
Write $G_a=N_a/D_a$ in lowest terms. As $H$ is not constant on the general fiber, $D_a(H)$ does not vanish identically there, so by \cref{lem:descent} $g=A(f,H)/B(f,H)$ with coprime $A,B$, $\deg_YB\le1$ and $A(a,Y)/B(a,Y)=G_a$ for general $a$. By the arcs, $H$ is not constant on some component of each fiber, so \cref{prop:JD} gives $A/B\in\C^\times Y+\C[X]$, and $G_a$ has degree one.
\end{proof}

\section{Degree six}\label{sec:six}

By \cref{prop:shapes} the pole shape is $(2,5,1,3,5)$, $(3,5,1,2,5)$ or two copies of $(2,3,1,1,2)$, and in each case $g$ has two poles, of orders $5$ and $1$ or $3$ and $3$, so that $r_\infty=4$.

For $(2,5,1,3,5)$ and $(3,5,1,2,5)$, \cref{lem:single} and \cref{lem:numbers}(d) give $k-l\ge14$, so \cref{lem:xside} gives $2p-2\ge-12+4+7$ and $p\ge1$. But $\Gamma$ is rational by \cref{cor:Hdeg}.

For two copies of $(2,3,1,1,2)$, \cref{lem:twoR1}(b) gives $k-l\ge18i\ge36$, as $i\ge2$, so \cref{lem:xside} gives $2p-2\ge-12+4+18$ and $p\ge6$. So $\Gamma$ is not rational, and by \cref{cor:Hdeg}, $H$ has degree two on $\Gamma$, with simple poles at the two poles $\Pi_1,\Pi_2$ of $g$, so $\sigma$ exchanges them. If $g\circ\sigma\ne g$, \cref{lem:fix} gives $2p+2\le3+3$, that is, $p\le2$. So $g\circ\sigma=g$, and $g=G_a(H)$ on the general fiber $f=a$ with $G_a$ of degree three. A finite pole of $G_a$ would give a pole of $g$ outside $H^{-1}(\infty)=\{\Pi_1,\Pi_2\}$, so $G_a$ is a cubic polynomial. By \cref{lem:sep}, \eqref{eq:sep} holds at both vertices, and $H$ has a pole of order $1=t$ at $\Pi_1$, so \cref{lem:arc} applies, and \cref{prop:last} with $r=3$ excludes this shape.

\section{Degree seven}\label{sec:seven}

By \cref{prop:shapes} the pole shape is $(2,3,1,1,2)+(2,3,1,2,3)$. The poles of $g$ are a point $\Pi$ of order $3$ over the first vertex and points $\Pi'$ and $\Pi_0$ of orders $3$ and $1$ over the second, so $r_\infty=4$.

\begin{proposition}\label{prop:seven}
In the shape $(2,3,1,1,2)+(2,3,1,2,3)$, $k-l\ge36$.
\end{proposition}

\begin{proof}
Let $G_1$ and $G_2$ be the next splits after the merge as in \cref{lem:sevenmerge}, and write $K,\gamma,\nu,i$ for the numbers at the merge. By \eqref{eq:sum}, with no side,
\[
\Delta_{\rm merge}=\Delta_{G_1}+\Delta_{G_2}+\frac i\nu\,\gamma\Bigl(\frac\nu{\varepsilon_1}+\frac\nu{\varepsilon_2}-1\Bigr),
\]
and $\Delta_{G_1}=(i/\varepsilon_1)(K-\gamma)=2i$ by \cref{lem:numbers}(b) and \eqref{eq:sevenmerge}, the multiplicity toward $G_1$ being $1$ by \cref{lem:edge}, as $M_{G_1}=1$ by \cref{lem:twoR1}(a). One of $\varepsilon_1,\varepsilon_2$ is $1$, so the bracket is at least $\nu$, and $\gamma\ge1$; hence $\Delta_{\rm merge}\ge\Delta_{G_2}+3i\ge\Delta_{G_2}+3J_{G_2}$, by \cref{lem:J}. Along the arm of $(2,3,1,2,3)$, $\Delta$ does not increase toward the vertex and $J_F\ge2J_G$ for consecutive splits, by \cref{lem:numbers}(c) and \cref{lem:J}. With \cref{lem:numbers}(d) this gives $k-l\ge\Delta_G+3J_G$ for every split $G$ on that arm.

By \cref{lem:sevenmerge}, $G_2$ is not a pole vertex, so the closest preceding split $F$ of $(2,3,1,2,3)$ lies on the arm, and \cref{lem:E}(a) gives $k-l\ge\Delta_F+3J_F\ge18+18=36$.
\end{proof}

By \cref{lem:xside}, $2p-2\ge-14+4+18$, so $p\ge5$. So $\Gamma$ is not rational, and by \cref{cor:Hdeg}, $H$ has degree two on $\Gamma$, with simple poles at $\Pi$ and $\Pi'$, which $\sigma$ exchanges. If $g\circ\sigma=g$, then $g$ is a rational function of $H$ and has even degree, but $d=7$. So $g\circ\sigma\ne g$, and in \cref{lem:fix} the points $\Pi$ and $\Pi'$ contribute $3+3$. If $\sigma\Pi_0\ne\Pi_0$, then $g$ is finite at $\sigma\Pi_0$, and $\Pi_0$ and $\sigma\Pi_0$ contribute $1+1$; if $\sigma\Pi_0=\Pi_0$, it contributes $1$ and lies in $\mathcal F$. In both cases $2p+2\le8$, so $p\le3$, a contradiction.

\section{Degree eight}\label{sec:eight}

By \cref{prop:shapes} the pole shape is $(2,3,2,2,3)$, $(2,7,1,4,7)$, $(4,7,1,2,7)$, two copies of $(2,3,1,2,3)$ or two copies of $(3,4,1,1,3)$.

\subsection{The shapes with one vertex}
For $(2,7,1,4,7)$ and $(4,7,1,2,7)$ the poles of $g$ have orders $7$ and $1$, so $r_\infty=6$. By \cref{lem:S2}, \cref{lem:single}(c) and \cref{lem:numbers}(d), $k-l\ge17$, so $r_x\ge9$ by \cref{lem:xside}, and $2p-2\ge-16+6+9$, that is, $p\ge1$. But $\Gamma$ is rational by \cref{cor:Hdeg}. For $(2,7,1,4,7)$ the data $(\nu,a,b,K,q)=(3,15,10,2,4)$ with one nonzero side orbit satisfy the relations of \cref{lem:numbers}, with $z=3/5$ and $j=30$. At the terminal split they would give $(k,l)=(30,12)$, where $r_x\ge\max\{(k-l)/2,k-2l\}=9$ is just enough to force $p\ge1$.

For $(2,3,2,2,3)$ the poles of $g$ are a point $\Pi_6$ of order $6$ and a point $\Pi_2$ of order $2$, so $r_\infty=6$. By \cref{lem:S1} and \cref{lem:numbers}(d), $k-l\ge36$, and \cref{lem:xside} gives $2p-2\ge-16+6+18$, so $p\ge5$.

\subsection{Two copies of \texorpdfstring{$(3,4,1,1,3)$}{(3,4,1,1,3)}}
The poles of $g$ are two points $\Pi_4,\Pi'_4$ of order $4$, so $r_\infty=6$. By \cref{lem:twoR1}(b), $k-l\ge18i\ge54$, as $i\ge3$, and \cref{lem:xside} gives $2p-2\ge-16+6+27$, so $p\ge10$.

\subsection{Two copies of \texorpdfstring{$(2,3,1,2,3)$}{(2,3,1,2,3)}}
The poles of $g$ are two points $\Pi_3,\Pi'_3$ of order $3$ and two points $\Pi_1,\Pi'_1$ of order $1$, so $r_\infty=4$. By \cref{lem:EEmerge} the next splits after the merge are both pole vertices or neither.

\begin{lemma}\label{lem:EEdirect}
If both next splits after the merge $F$ are pole vertices, then $\Delta_F\ge37$, or $\Delta_F=30$ and at $F$ the roots of $\chi_F$ form two nonzero orbits of five double roots, $P_F$ is a constant times $\chi_F^2$, and $K=4$ and $b=16$, so that $j=40$, $M=4$ and $z=3/4$.
\end{lemma}

\begin{proof}
Both next splits are vertices $(2,3,1,2,3)$, with $j=4$ and $\Delta=6$. By \cref{lem:edge} both directions have $iq=4$, so the same multiplicity $q$, which divides $M=2$ at the vertices, and by \cref{lem:EEmerge} both have $\varepsilon=1$; so \cref{lem:numbers}(b) gives $Kq-\gamma=3q/2$. As $K$ and $\gamma$ are integers, $q=2$, so $i=2$, $\gamma=2K-3$, the sides are simple, and a side forces $\gamma>K$, that is, $K\ge4$. By \eqref{eq:sum}, where $\nu/\varepsilon=\nu$ for both directions, ${\Delta_F=12+(2/\nu)[K\tau+(2K-3)(2\nu-1)]}$.

Let $\nu=1$. Then $\Delta_F=6+2K(\tau+2)$, $a=\tau+4$ and $b=Ka/\gamma$. If $\tau=0$, then $b=4K/(2K-3)$; as $2K-3$ is odd and its common divisor with $K$ divides $3$, $2K-3$ divides $3$, and $(K,b)$ is $(2,8)$ or $(3,4)$. Then $\chi$ has two double roots and $b/2$ is an integer, which \cref{lem:residue} excludes. If $\tau\ge1$, then $K\ge4$, and $\Delta_F\le36$ needs $K(\tau+2)\le15$, so $\tau=1$ and $K\in\{4,5\}$. Then $a=5$, and $b=4$ with $M=1$, excluded because the merge has $M\ge2$, or $b=25/7$.

Let $\nu\ge2$. Then $\tau=h+n\nu$, with $h\in\{0,1\}$ the multiplicity of $0$ as a side and $n$ the number of nonzero side orbits, and
\[
\Delta_F=12+2K\Bigl(n+\frac h\nu\Bigr)+2(2K-3)\Bigl(2-\frac1\nu\Bigr).
\]
If $\tau=0$, then $a=4\nu$, and $\gamma b=Ka$ reads $(2K-3)b=4\nu K$. As $b$ is prime to $\nu$, $b$ divides $4K$; with $4K=bt'$ we get $2K-3=\nu t'$ and $t'(b-2\nu)=6$, where $b\equiv1\pmod\nu$. For $t'=1$, $\nu$ divides $5$, so $\nu=5$, $b=16$ and $K=4$; $t'=2$ gives $\nu=2$ and $K=7/2$; $t'=3$ gives $\nu=1$; and $t'=6$ gives the odd $b=2\nu+1$ and $K=3b/2$. So $(\nu,a,b,K)=(5,20,16,4)$, and then $\Delta_F=30$; then $M=4$, $z=3/4$ and $j=40$. If $n\ge1$, then $\Delta_F\ge12+2Kn+3(2K-3)$, which exceeds $36$ unless $n=1$ and $K=4$; then $\Delta_F=40+(8h-10)/\nu\le36$ forces $h=0$ and $\nu=2$, where $a=10$ and $b=Ka/\gamma=8$ is not $1$ modulo $2$. If $n=0$ and $h=1$, then $\Delta_F=8K-(2K-6)/\nu\ge7K+3$, so $K=4$ and $\Delta_F=32-2/\nu$, an integer only for $\nu=2$, where $a=9$ and $b=36/5$.
\end{proof}

\begin{lemma}\label{lem:EEabove}
If the merge is the split with $\Delta=30$ of \cref{lem:EEdirect} and is not the terminal split, then $k-l\ge40$.
\end{lemma}

\begin{proof}
Let $F'$ be the split before the merge, with numbers $K',\gamma',\nu',i',\tau$. It has one descending direction, whose multiplicity $q'$ divides $M=4$ and is at least $2$, by \cref{cor:prop}(c) and \cref{lem:edge}; so $q'\in\{2,4\}$, $i'=40/q'$, and $K'q'-\gamma'=3\varepsilon q'/4$ by \cref{lem:numbers}(b). Let $E=\Delta_{F'}-30=(i'/\nu')[K'\tau+\gamma'(\nu'/\varepsilon-1)]$, by \eqref{eq:sum}. If $q'=2$, then $\varepsilon$ is even, so the root is $0$ and $\varepsilon=\nu'$; the sides of $F'$ form nonzero orbits, so $\tau\ge\nu'$ and $E=(20/\nu')K'\tau\ge20K'\ge20$. Let $q'=4$. If $\nu'=1$, or the root is $0$, then $E=(10/\nu')K'\tau\ge10K'\ge10$, since $\tau\ge\nu'$. Otherwise $\varepsilon=1$, $\gamma'=4K'-3$ and $E\ge10\gamma'(1-1/\nu')\ge5\gamma'$, which is at least $25$ if $K'\ge2$. If $K'=1$, then $\gamma'=1$ and $\rho=1$, so there is no side, $a=4\nu'$ and $b=K'a/\gamma'=4\nu'$, which is not $1$ modulo $\nu'$. So $\Delta_{F'}\ge40$, and $k-l\ge40$ by \cref{lem:numbers}(d).
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:EE}
In the shape $(2,3,1,2,3)+(2,3,1,2,3)$, either $k-l\ge37$, or ${(k,l)=(40,10)}$. In both cases $r_x\ge19$, and $p\ge5$.
\end{proposition}

\begin{proof}
If neither next split after the merge is a pole vertex, each lies on an arm and has $\Delta\ge18$, by \cref{lem:E}(a) at the closest preceding split of its vertex and because $\Delta$ does not increase toward the vertex. The last term of \eqref{eq:sum} at the merge is positive, so $\Delta_{\rm merge}\ge37$, as it is an integer. If both are pole vertices, \cref{lem:EEdirect} and \cref{lem:EEabove} give $k-l\ge37$, or the merge is the terminal split with $j=k=40$ and $z=1-l/k=3/4$, that is, $(k,l)=(40,10)$.

If $k-l\ge37$, \cref{lem:xside} gives $r_x\ge37/2$, so $r_x\ge19$. If $(k,l)=(40,10)$, it gives $r_x\ge k-2l=20$. Then $2p-2\ge-16+4+19$, so $p\ge5$. With $k-l=36$ this would give only $p\ge4$.
\end{proof}

\subsection{The end of the proof}
In the shapes $(2,3,2,2,3)$, $(2,3,1,2,3)+(2,3,1,2,3)$ and $(3,4,1,1,3)+(3,4,1,1,3)$ we have $p\ge5$, so $\Gamma$ is not rational, and by \cref{cor:Hdeg}, $H$ has degree two on $\Gamma$: with a double pole at $\Pi_6$, simple poles at $\Pi_3$ and $\Pi'_3$, or simple poles at $\Pi_4$ and $\Pi'_4$, respectively. So $\sigma$ fixes $\Pi_6$, exchanges $\Pi_3$ and $\Pi'_3$, and exchanges $\Pi_4$ and $\Pi'_4$.

Suppose $g\circ\sigma\ne g$ and apply \cref{lem:fix}. For $(3,4,1,1,3)+(3,4,1,1,3)$ the sum is $4+4$, so $p\le3$. For $(2,3,2,2,3)$, $\Pi_6$ contributes $6$ and lies in $\mathcal F$, and $\Pi_2$ contributes $2$ and lies in $\mathcal F$ if $\sigma\Pi_2=\Pi_2$, while otherwise $\Pi_2$ and $\sigma\Pi_2$ contribute $2+2$; so $2p+2\le10$ or $2p+2\le11$. For $(2,3,1,2,3)+(2,3,1,2,3)$, $\Pi_3$ and $\Pi'_3$ contribute $3+3$, and $\Pi_1$, $\Pi'_1$ and their images contribute at most $4$, counting $\mathcal F$, so $2p+2\le10$. In each case $p\le4$, against $p\ge5$. So $g\circ\sigma=g$, and $g=G_a(H)$ on the general fiber $f=a$ with $G_a$ of degree four.

For $(3,4,1,1,3)+(3,4,1,1,3)$ the poles of $g$ lie over $H=\infty$, so $G_a$ is a polynomial. For $(2,3,2,2,3)$, $\sigma$ fixes $\Pi_2$, the only pole of order $2$, which is then a ramification point of $H$; so $G_a$ has a pole of order $3$ at infinity and a simple pole at $H(\Pi_2)$. For $(2,3,1,2,3)+(2,3,1,2,3)$, $\sigma$ preserves $\{\Pi_1,\Pi'_1\}$, and a fixed point among them would be a ramification point of $H$ at which $g$ has a pole of even order; so $\sigma$ exchanges $\Pi_1$ and $\Pi'_1$, and $G_a$ has a pole of order $3$ at infinity and a simple pole at $H(\Pi_1)=H(\Pi'_1)$.

In each shape \eqref{eq:sep} holds at every pole vertex by \cref{lem:sep}, and $H$ has a pole of order $t$ over a pole vertex: $t=2$ at $\Pi_6$, and $t=1$ at $\Pi_3$ and at $\Pi_4$. So \cref{lem:arc} applies, and \cref{prop:last} with $r=4$ excludes these shapes. This completes the proof of \cref{thm:main}, and with \cref{prop:small} that of \cref{cor:nine}.

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper and its results were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Fable~5.2 in Claude Code and OpenAI's GPT-6.3 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result. The system also searched the literature and checked the citations against reliable sources. The author read the paper and takes full responsibility for all of the paper's contents.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}